\documentclass[11pt,a4paper]{article}
\makeatletter
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[top=25.5mm,bottom=25mm,left=30mm,right=27mm,headheight=24pt,headsep=20pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{newpxtext,newpxmath}
\newcommand*{\SourceSansPro@scale}{0.94}% select T1 directly, no LY1 encoding needed

\usepackage{microtype}
\usepackage{tikz,fancyhdr,needspace,booktabs,array}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{colorlinks=true,urlcolor=jade,linkcolor=jade,citecolor=jade,
  hypertexnames=false,pdfauthor={Sinity},pdfdisplaydoctitle=true}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{27E8}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27E9}{\ensuremath{\rangle}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\definecolor{ink}{HTML}{152B38}
\definecolor{bodyink}{HTML}{17232B}
\definecolor{jade}{HTML}{006F68}
\definecolor{clay}{HTML}{994925}
\definecolor{plum}{HTML}{6A4C93}
\definecolor{muted}{HTML}{4B626B}
\definecolor{thinrule}{HTML}{B9CDCC}
\definecolor{sea}{HTML}{D9EFEB}
\definecolor{paper}{HTML}{F0F5F5}
\definecolor{warm}{HTML}{F9E5D8}
\definecolor{amber}{HTML}{FFF4DC}
\colorlet{lacquer}{clay}\colorlet{wash}{paper}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{7pt plus 1.5pt minus 1.5pt}%
  \setlength{\belowdisplayskip}{7pt plus 1.5pt minus 1.5pt}%
  \setlength{\abovedisplayshortskip}{4pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{7pt plus 1.5pt minus 1.5pt}%
  \color{bodyink}}
\newcommand{\smallcapline}[1]{{\sffamily\bfseries\fontsize{8.4}{10}\selectfont\textls[120]{#1}}}
\newcommand{\orient}[1]{\textcolor{jade}{\smallcapline{#1}}}
\newcommand{\hairline}{\par\nointerlineskip{\color{thinrule}\hrule height .45pt}\nointerlineskip}
\newcommand{\masthead}[1]{{\color{muted}\sffamily\fontsize{9.2}{11}\selectfont #1}}
\newcommand{\slashsep}{\hspace{1.2em}\textcolor{thinrule}{/}\hspace{1.2em}}
\newcommand{\bd}[1]{\textbf{\color{ink}#1}}
\newcommand{\lead}[1]{\par\noindent\bd{#1}\enspace}
\newcommand{\word}[1]{\textnormal{\texttt{#1}}}
\newcommand{\lean}[1]{\leavevmode{\ttfamily\small\detokenize{#1}}}% Lean names, _ allowed
\newcommand{\flushend}[1]{\unskip\nobreak\hfil\penalty50\hskip1em\hbox{}\nobreak\hfil\hbox{#1}%
  {\parfillskip=0pt\finalhyphendemerits=0\par}}
\newcommand{\pmark}{\flushend{\textcolor{jade}{$\blacksquare$}}}

\newcommand{\@field}{}\newcommand{\field}[1]{\renewcommand{\@field}{#1}}
\newcommand{\@short}{}\newcommand{\shorttitle}[1]{\renewcommand{\@short}{#1}}
\newcommand{\@version}{}\newcommand{\version}[1]{\renewcommand{\@version}{#1}}
\newcommand{\@pdate}{}\newcommand{\paperdate}[1]{\renewcommand{\@pdate}{#1}}
\newcommand{\@flinks}{}\newcommand{\footlinks}[1]{\renewcommand{\@flinks}{#1}}
\newcommand{\papertitle}[3][30]{\thispagestyle{opening}\pdfbookmark[0]{\@short}{title}%
  {\fontsize{#1}{\fpeval{1.14*#1}}\selectfont\bfseries\color{ink}#2\par}\vspace{8pt}%
  {\sffamily\color{ink}\large\bfseries Sinity\par}%
  {\sffamily\small\color{muted}#3\par}\vspace{9pt}}
\AtEndDocument{\label{lastpage}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{thinrule}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{opening}{%
  \fancyhead[L]{\color{jade}\smallcapline{\@field}}%
  \fancyhead[R]{\masthead{\ifx\@version\@empty\else\@version\slashsep\fi\@pdate}}%
  \fancyfoot[L]{\masthead{\@flinks}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-10pt plus -3pt minus -2pt}{2.6pt}%
  {\color{jade}\sffamily\bfseries\fontsize{12.6}{15.5}\selectfont}}
\newcommand{\parttitle}[2]{\Needspace{7\baselineskip}\par\addvspace{16pt}%
  \phantomsection\def\@currentlabel{#1}\label{sec:#1}\pdfbookmark[1]{#1\space\space#2}{sec:#1}%
  {\color{ink}\fontsize{18}{22}\selectfont\bfseries
  \noindent\llap{\textcolor{jade}{\fontsize{15}{18}\selectfont #1}\hspace{11pt}}#2\par}%
  \nobreak\vspace{1.5pt}\@afterheading}
\let\stitle\parttitle
\newcommand{\@leansmall}[1]{{\ttfamily\detokenize{#1}}}
\newcommand{\@endtag}{}
\newcommand{\stmt}[2][jade]{\par\if@nobreak\vspace{2pt}\nobreak\else\Needspace{3\baselineskip}\addvspace{7pt}\fi\gdef\@endtag{}%
  \noindent\textcolor{#1}{\smallcapline{#2}}\quad\ignorespaces}
\newcommand{\thm}[2]{\stmt{THEOREM #1}\gdef\@endtag{\@leansmall{#2}}}
\newcommand{\lem}[2]{\stmt{LEMMA #1}\gdef\@endtag{\@leansmall{#2}}}
\newcommand{\cathm}[1]{\stmt[clay]{COMPUTER-ASSISTED THEOREM #1}}
\newcommand{\wthm}[1]{\stmt[clay]{THEOREM #1}\gdef\@endtag{\textcolor{clay}{\sffamily written proof, not formalized}}}
\newsavebox{\@tagbox}
\newcommand{\upr}{\ifx\@endtag\@empty\par\else
  \sbox{\@tagbox}{\footnotesize\color{muted}[\@endtag]}%
  \ifdim\wd\@tagbox>\linewidth\par{\raggedleft\footnotesize\color{muted}[\@endtag]\par}%
  \else\flushend{\usebox{\@tagbox}}\fi\fi\gdef\@endtag{}\addvspace{3pt}}
\newcommand{\leanend}[1]{\flushend{\footnotesize\color{muted}[\@leansmall{#1}]}}% inside \thmbox
\newcommand{\pf}{\par\noindent\textit{Proof.}\ \ignorespaces}

\renewcommand{\tagform@}[1]{\maketag@@@{\color{jade}\sffamily\small(\ignorespaces#1\unskip\@@italiccorr)}}
\newcommand{\fig}[3]{\par\addvspace{9pt}\noindent\begin{minipage}{\linewidth}{\centering #2\par}\vspace{7pt}%
  {\small\bd{Figure #1.}\enspace #3\par}\end{minipage}\par\addvspace{9pt}}
\newcommand{\tabcap}[2]{\par\nobreak\vspace{2pt}{\small\bd{Table #1.}\enspace #2\par}\vspace{5pt}}
\newenvironment{leantable}[1][Lean name]{\par\addvspace{6pt}\noindent\begin{minipage}{\linewidth}\centering\small
  \renewcommand{\arraystretch}{1.12}\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.77\linewidth}@{\hspace{4mm}}l@{}}\toprule
  {\sffamily\bfseries #1}&{\sffamily\bfseries In this paper}\\\midrule}{\bottomrule\end{tabular}\end{minipage}\par\addvspace{8pt}}

\newcommand{\entry}[2]{\par\noindent\hangindent=1.7em\hangafter=1%
  \makebox[1.7em][l]{\textcolor{jade}{\sffamily\bfseries #1}}#2\par}
\newlength{\bibwidth}
\newcommand{\references}{\par\addvspace{14pt}\Needspace{6\baselineskip}\hairline\vspace{7pt}%
  \phantomsection\pdfbookmark[1]{References}{refs}\orient{REFERENCES}\par\nobreak}
\newcommand{\bibentry}[2]{{\small\emergencystretch=3em\par\noindent\hangindent=\bibwidth\hangafter=1%
  \hypertarget{bib:#1}{\makebox[\bibwidth][l]{\textcolor{jade}{\sffamily\bfseries #1}}}#2\par}}
\renewcommand{\cite}[2][]{\textcolor{jade}{[\def\@sep{}\@for\@k:=#2\do{\@sep\def\@sep{,\,}%
  \hyperlink{bib:\@k}{\@k}}%
  \if\relax\detokenize{#1}\relax\else, #1\fi]}}
\newcommand{\provenance}[1]{\par\addvspace{12pt}\Needspace{4\baselineskip}\hairline\vspace{7pt}{\sffamily\small\color{muted}\bd{Provenance.} #1\par}}
\newcommand{\offer}[2]{\begin{tikzpicture}[x=9mm,y=1mm,baseline=0]
  \foreach \l/\k [count=\i] in {#2} {\global\let\offern\i}
  \coordinate (r) at ({(\offern+1)/2},15);
  \foreach \l/\k [count=\i] in {#2} {\if x\k
      \draw[clay,line width=.7pt,densely dashed] (r)--(\i,3.2);\draw[clay,line width=.7pt,fill=white] (\i,0) circle[radius=2.5mm];
      \node[inner sep=0pt,text=clay] at (\i,0) {\small\word{\l}};
    \else\draw[jade,line width=.8pt] (r)--(\i,3.2);\fill[jade] (\i,0) circle[radius=2.6mm];
      \node[inner sep=0pt,text=white] at (\i,0) {\small\word{\l}};\fi}
  \fill[ink] (r) circle[radius=.8mm];\node[anchor=south,inner sep=5pt] at (r) {\word{#1}};
\end{tikzpicture}}
\makeatother
\hypersetup{pdftitle={When are there at least 2d\textasciicircum n independent transversals?},pdfsubject={Classes of partitioned graphs for which the conjectured sharp lower bound is proved},pdfkeywords={independent transversals, counting, maximum degree, stable polynomials, permanents}}
\field{GRAPH THEORY}\paperdate{24 December 2026}
\shorttitle{Counting independent transversals: known classes}
\footlinks{\hyperref[sec:1]{Table of classes}\slashsep\hyperref[sec:11]{Earlier work}}
\newcommand{\IT}{\operatorname{IT}}
\newcommand{\SL}{\textcolor{jade}{\sffamily\bfseries Lean}}
\newcommand{\SH}{\textcolor{clay}{\sffamily\bfseries Written}}
\newcommand{\E}{\operatorname{\mathbf E}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\PP}{\mathbf P}
\begin{document}
\papertitle[25]{When are there at least $2d^n$\\independent transversals?}{Directed by Sinity. Proofs, computations and text by AI systems. No human mathematical review.}
{\small
\lead{Abstract.}
Take $n$ rows of $2d$ labels and a graph in which every label has at most $d$ neighbours. It is conjectured that one label can be chosen from every row, with no two adjacent, in at least $2d^n$ ways. The conjecture is open, but it is proved for many classes of graphs. We list these classes with their sources and say which proofs are verified in Lean, and we add new ones. The first is a condition on local degrees, verified in Lean: for every row, add up over the other rows the largest number of neighbours that one of their labels has in this row; it is enough that these sums are at most $1.47\,d$. For $n\ge24$, and if these largest numbers are the same in both directions, this follows already from a recent theorem of Lin and Mudrock. A more general bound, also in Lean, contains both: the rows are divided into layers, and only the links from earlier layers and from the same layer count. Also in Lean are classes in which almost all rows have few partners or nested neighbourhoods, graphs in which $d/2$ labels of every row have no neighbours, and a class with perfect conflict graphs. Written proofs treat rows in which $d$ labels have the same neighbours, subdivided graphs of rows, labels of two colours, and bipartite graphs of rows. Then we fix one row and ask whether the geometric mean of the numbers of choices through its labels is always at least $d^{n-1}$. This would prove the conjecture. We prove it for $n\le4$, and also if the other rows fall into groups of at most three rows, or groups that form forests, where a label of the fixed row may even have $d$ neighbours in every group; for groups of at most two rows this is in Lean. Two appendices give counterexamples to two approaches, show where these approaches do work, and prove a product inequality for forests of rows.\par}

\stitle{1}{The conjecture and the known classes}

Let $G$ be a graph whose vertices, the \emph{labels}, are divided into $n\ge1$ \emph{rows} of $2d$ labels, such that every label has at most $d$ neighbours in other rows. Edges inside a row play no role. Two adjacent labels of different rows are \emph{in conflict}. An \emph{independent transversal} consists of one label from every row, no two in conflict; $\IT(G)$ is their number. Haxell \cite{H01} proved $\IT(G)\ge1$. Buys, Kang and Ozeki \cite{BKO} conjectured much more; in the form of \cite[Conjecture~4]{CHKW}:
\[
\IT(G)\ \ge\ 2d^n .
\]
There is equality for the \emph{ring}: the rows form a cycle, each row has one half for each of its two neighbours, and facing halves are completely joined.

Table~1.1 lists the main classes for which we know a proof. Two rows are \emph{linked} if there is a conflict between them; the \emph{graph of rows} has the rows as vertices and the links as edges. If a line has only a condition on the graph of rows, the bound holds for every $G$ with such a graph of rows. The classes overlap, and we do not list those that lie inside another one of the table for an obvious reason.

\lead{What is new.} We can say this only as far as the comparison in Section~11 goes. The proofs of Theorems~A and~3.1 use standard steps, greedy choice and a random order. In our setting Theorem~A contains Theorems~3.1 and~3.2 and the theorem of Lin and Mudrock \cite{LM} of 14~December 2026, from which its condition on sets of rows and the form of its bound are taken; what it adds is the random order inside the layers. We claim nothing about its novelty beyond the comparison in Section~11. Part of Theorem~3.1 is contained in their theorem: the bound with $1.47\,d$ for $n\ge24$, if the largest numbers of neighbours are the same in both directions for every pair of rows (see Section~3). The steps for a row with one or with two partners are due to science-prince. So is the argument that carries a bound for a fixed number of rows over to conflicts of any strength (Lemma~2.1). With the theorem on seven rows they give the part of Theorem~4.1 without nested rows; new there is the averaging, which allows a mixture. For Theorems~3.3, 4.3, 4.4, 5.1, 6.1, 7.1, 8.1, 9.1 and 10.1 we found no earlier version. The method of Section~10.2 is standard. Theorem~10.5 adds weights to a theorem of~\cite{CP}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}>{\raggedright}p{.46\linewidth}>{\raggedright}p{.215\linewidth}>{\raggedright}p{.135\linewidth}>{\raggedright\arraybackslash}p{.075\linewidth}@{}}
\toprule
\textsf{\textbf{Class}}&\textsf{\textbf{Method}}&\textsf{\textbf{Source}}&\textsf{\textbf{Proof}}\\
\midrule
\multicolumn{4}{@{}l}{\textsf{\textbf{Small $n$ or $d$}}}\\
at most seven rows&identities between densities, found by computer&\cite{CHKW}, \cite{BW}, \cite{SR}&\SL\\
$d=2$; the bound is $2^{n+1}$&entropy and local changes&\cite{SR}&\SL\\
\midrule
\multicolumn{4}{@{}l}{\textsf{\textbf{Conditions on the graph of rows}}}\\
cactus graphs (every link lies in at most one cycle)&deleting rows&\cite{SPa}&\SH\\
trees of links, cycles and books $K_{2,t}$, $t\ge4$, with or without a link between the two rows; $t=2,3$ under restrictions&deleting rows, integration over two rows&\cite{SPa}&\SH\\
four arbitrary rows with cactus graphs, each attached at one row&integration over the four rows&\cite{SPe}&\SH\\
every row linked to at most two others; average degree $\le d$ is enough&products of matrices&\cite{SPa,CP}&\SL\\
one arbitrary row; the others form trees and groups of three&contraction, sum over the arbitrary row&\cite{SPc}, \cite[6.2]{CP}&\SL\\
the same, if pairs of rows may also be merged along dense links, under conditions&merging, sum over the arbitrary row&\cite[6.6]{CP}&\SL\\
one row $r$; the others fall into groups of at most three rows or forests, without conflicts between groups; a label of $r$ may have $d$ neighbours in every group (groups of at most two rows: in Lean)&geometric mean over the row&Thm.~10.1&\SH\\
every link replaced by a path of length $\ge2$; $\IT\ge2^{m-k}d^n$&capacity of stable polynomials&Thm.~6.1&\SH\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}>{\raggedright}p{.46\linewidth}>{\raggedright}p{.215\linewidth}>{\raggedright}p{.135\linewidth}>{\raggedright\arraybackslash}p{.075\linewidth}@{}}
\toprule
\textsf{\textbf{Class}}&\textsf{\textbf{Method}}&\textsf{\textbf{Source}}&\textsf{\textbf{Proof}}\\
\midrule
\multicolumn{4}{@{}l}{\textsf{\textbf{Conditions on single rows, any graph of rows}}}\\
all rows but seven have nested neighbourhoods in two halves&deleting rows&\cite[8.4]{CP}&\SL\\
all rows but seven can be deleted by the four steps listed in Section~4&deleting rows&\cite{SPa}, with \cite{SR}&\SH\\
all rows but seven are nested as above, or have one partner, or two partners with $\le d^2$ conflicts each&averaging, then deleting&Thm.~4.1&\SL\\
every row has $d/2$ labels without conflicts; $\IT\ge(\frac65d)^n$&two orders of the rows&Thm.~3.3&\SL\\
all rows but two have $d$ labels with the same neighbours; no two of these halves completely joined&deleting rows&\cite[5.4]{CP}&\SL\\
all rows but $k$ have such a half, $t$ pairs are completely joined, $k+t\le7$&splitting labels&Thm.~5.1&\SH\\
every row has $d$ labels, all these independent&union bound&\cite[8.1]{CP}&\SL\\
rows can be removed one at a time, each blocked in at most $d$ labels by the remaining rows, and the bound holds for the components of the rest&greedy choice&\cite[8.8]{CP}&\SL\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}>{\raggedright}p{.46\linewidth}>{\raggedright}p{.215\linewidth}>{\raggedright}p{.135\linewidth}>{\raggedright\arraybackslash}p{.075\linewidth}@{}}
\toprule
\textsf{\textbf{Class}}&\textsf{\textbf{Method}}&\textsf{\textbf{Source}}&\textsf{\textbf{Proof}}\\
\midrule
\multicolumn{4}{@{}l}{\textsf{\textbf{Conditions on the conflicts}}}\\
for every row, the largest numbers of neighbours that a label of each other row has in it have sum $\le1.47\,d$&random order of the rows&Thm.~3.1; partly \cite{LM}&\SL\\
at most seven arbitrary rows; the others satisfy the condition of Theorem~3.2 on $e_i$ and $f_i$ (sum $\le1.58\,d$ for a row not linked to the seven)&core first, then random order&Thm.~3.2&\SL\\
the rows can be divided into layers such that the links into each row from earlier layers and from its own have sum $\le kd$, $k<2$, and the totals $E$, $F$ satisfy the inequality after Theorem~A (Theorem~A itself: in Lean)&layers in turn, random order inside&Thm.~A; single rows \cite{LM}&\SH\\
at most $\delta d$ neighbours of a label in any one row, $\delta=1/(2\cdot10^{32})$&random partial choice&\cite[7.1]{CP}&\SL\\
the same between groups of at most $k<n$ rows, each with the forest structure of \cite[5.1]{CP}; $\delta$ depends on $k$&random partial choice in groups&\cite[7.3]{CP}&\SL\\
dense links form a forest between groups&merging along links&\cite[5.1]{CP}&\SL\\
the rows are divided into pairs with $\ge\frac{28}{15}d^2$ conflicts inside each pair&random choices in pairs, recurrence&\cite{SPa}&\SH\\
average degree $\le d/2$ in every row; $\IT\ge(n+1)d^n$&recurrence&\cite{SPa}&\SH\\
conflicts lie in $n$ pieces of $2d$ labels, each inside a $d$-regular graph&permanents, stable polynomials&\cite[4.1]{CP}&\SL\\
neighbours in different rows are adjacent&capacity&\cite{BW}, \cite[8.5]{CP}; with weights Thm.~10.5&\SL\\
two colours, conflicts only between them, $\ge\frac25d$ labels of each colour per row; a label meets at most half of the other colour in a single row&coin tosses, convexity&Thm.~7.1&\SH\\
two groups of rows, conflicts only between them, all degrees $d$; sums of the largest numbers of neighbours in single rows $\le2d$&permanents, forests&Thm.~8.1&\SH\\
the graph of conflicts, with every row made a clique, is perfect; at most $(n-1)d^2$ conflicts, or at most $\frac d2$ neighbours of a label in any one other row&entropy, perfect graphs&Thm.~9.1&\SL\\
every block of the graph of rows has two rows, or satisfies the previous condition with at most $(n_B-1)d^2$ conflicts, $n_B$ its number of rows, or neighbours of a label in different rows of the block are adjacent; at most $d$ neighbours of a label in every block&gluing at a row&Thms.~10.4, 10.5&\SH\\
\bottomrule
\end{tabular}
\end{center}
\tabcap{1.1}{Classes with $\IT(G)\ge2d^n$, in three parts. A number after \cite{CP} is that of the theorem there, where the exact hypotheses are stated. ``Lean'' means that the statement is verified in Lean; the earlier proofs of the authors named may be written ones. ``Written'' means a written proof without formal verification. Theorems~3.1 to~10.5 are proved below.}

\stitle{2}{Weighted systems}

Throughout, a \emph{system} consists of finitely many rows with finitely many labels, a mass $m_v>0$ for every label such that every row has mass $2$, and numbers $t_{uv}=t_{vu}\in[0,1]$ for labels $u,v$ of different rows, the \emph{strength} of their conflict, such that every label has \emph{load}
\[
\sum_v m_v\,t_{uv}\ \le\ 1 .
\]
Let $Z$ be the sum, over all choices of one label from every row, of the product of the masses and of the factors $1-t_{uv}$ over all pairs of chosen labels. A graph $G$ as in Section~1 gives a system with $m_v=1/d$ and $t_{uv}\in\{0,1\}$, and $\IT(G)=d^nZ$. So the conjecture says $Z\ge2$. If all $t_{uv}$ are $0$ or $1$ we call the system a \emph{graph with masses}. The \emph{conflict mass} of two rows is $\sum m_um_vt_{uv}$ over their labels $u,v$; it is at most $2$, and in $G$ it is the number of conflicts divided by $d^2$.

We use two known results.

\stmt{LEMMA 2.1}A system with at least one and at most seven rows has $Z\ge2$.\upr

\pf For a graph with masses this is Theorem~9.1 of \cite{CP}, proved in \cite{SR}, for $4$ to $7$ rows, and Theorem~8.7 of \cite{CP} for at most three; in Lean it is \lean{NestedHalves.rowBound_of_le_seven}. In general, reduce the strengths a little to make them rational; the loads do not grow, and $Z$ is continuous in the strengths. Let $M$ be a common denominator. Replace every label $x$ by copies $(x,i)$, $i\in\mathbb Z/M$, of mass $m_x/M$. For every pair of rows choose a random shift $\sigma\in\mathbb Z/M$, and join $(x,i)$ to $(y,j)$ if $j-i-\sigma$ is one of the residues $0,\dots,Mt_{xy}-1$. For all shifts this is a graph with masses, and the load of $(x,i)$ is that of $x$. So its count is at least $2$. The mean of the count is $Z$, since two given copies of $x$ and $y$ are not in conflict with probability $1-t_{xy}$, independently for different pairs of rows.\pmark

Conflicts with strengths in $[0,1]$, and this way to carry a bound for a fixed number of rows over to them, with random matchings between copies in place of shifts, are due to science-prince \cite[\lean{PROGRESS.md}, Section~2]{SPa}.

\stmt{LEMMA 2.2 (deleting a row with two choices)}Let a system have at least two rows, and let one row consist of two labels $A,B$ of mass $1$. For $x$ in another row let $a_x,b_x$ be the strengths of its conflicts with $A$ and $B$. Delete the row and replace $t_{xy}$ by $t'_{xy}$ with $1-t'_{xy}=(1-t_{xy})(1-a_xb_y-b_xa_y)$. The result is a system, and $Z$ does not increase.\upr

\pf This is Lemma~8.3 of \cite{CP}. The row contributes the factor $\prod(1-a_x)+\prod(1-b_x)$ over the chosen labels $x$, which is at least $\prod(1-a_xb_y-b_xa_y)$ over the pairs of them by \cite[Theorem~8.2]{CP}. The load of $x$ grows by at most $\sum_ym_y(a_xb_y+b_xa_y)\le a_x+b_x$, which is what it loses.\pmark

\stitle{3}{Filling the rows in layers}

For rows $i\ne j$ let $D_{ji}\in[0,1]$ be the largest number of neighbours that a label of row $j$ has in row $i$, divided by $d$. Put $c_i=\sum_jD_{ji}$. This is an upper bound for the part of row $i$, in units of $d$ labels, that the other rows can block together. For a set $M$ of rows write $\IT(M)$ for the number of independent transversals of these rows alone, with $\IT(\emptyset)=1$.

Choose labels for the rows of $M$, without conflicts, and then fill the other rows one after another in some order, each with a label that is not in conflict with those chosen before. When row $i$ is filled, the labels chosen before block at most $dS_i$ of its $2d$ labels, where $S_i$ is the sum of $D_{ji}$ over the rows $j$ before $i$, those of $M$ included. So for every order with all $S_i\le2$
\begin{equation}
\IT(G)\ \ge\ \IT(M)\,d^{\,n-|M|}\prod_{i\notin M}(2-S_i).\tag{3.1}
\end{equation}
This greedy bound is well known; with $M=\emptyset$ it is \cite[Lemma~4]{LM}. The theorem of this section estimates the product for a good order. Divide the rows outside $M$ into \emph{layers}, which are filled in turn. For a row $i\notin M$ let $e_i$ be the sum of $D_{ji}$ over the rows $j$ in $M$ and in the layers before that of~$i$, and $f_i$ the sum over the other rows of its own layer. For $e,f\ge0$ with $e+f<2$ put
\[
\Gamma(e,f)=\begin{cases}
\frac12\log(2-e)+\frac12\log(2-e-f)&\text{if }f\le1,\\[2pt]
\frac13\log(2-e)+\frac13\log(2-e-f)+\frac16\log(1-e)+\frac16\log(3-e-f)&\text{if }f>1,
\end{cases}
\]
and $g(c)=\Gamma(0,c)$. So $\Gamma(e,0)=\log(2-e)$, and
\[
g(c)=\tfrac12\log(4-2c)\ \ (c\le1),\qquad g(c)=\tfrac13\log2+\tfrac13\log(2-c)+\tfrac16\log(3-c)\ \ (1\le c<2).
\]

\thm{A}{layers, layers_core, exists_layers, layers_closed}(a) If $e_i+f_i<2$ for every row $i\notin M$, then
\[
\IT(G)\ \ge\ \IT(M)\,d^{\,n-|M|}\exp\Bigl(\sum_{i\notin M}\Gamma(e_i,f_i)\Bigr).
\]
(b) Let $0<k<2$, and suppose that every nonempty set $A$ of rows contains a row $i$ with $\sum_{j\in A}D_{ji}\le k$. Then all rows can be divided into layers with $e_i+f_i\le k$ for every $i$. For all such layers, with $E=\sum_ie_i$ and $F=\sum_if_i$,
\[
\IT(G)\ \ge\ (2d)^n\Bigl(\frac{2-k}2\Bigr)^{E/k}\Bigl(\frac{e^{g(k)}}2\Bigr)^{F/k}.
\]\upr

There is no condition on the graph of rows. The theorem does not use the bound $d$ for the degrees. It uses $D_{ji}\le1$, and this only for two rows of the same layer. In Lean, (a) is \lean{layers} for $M=\emptyset$ and \lean{layers_core} for any~$M$; in (b), \lean{exists_layers} gives the layers and \lean{layers_closed} the bound.

\pf \emph{(a)} Fill the layers in turn, and the rows inside each layer in a uniformly random order. For some order the logarithm of the product in (3.1) is at least its mean, so it is enough that $\E\log(2-e-T)\ge\Gamma(e,f)$ for each row~$i$, where $e=e_i$, $f=f_i$, and $T$ is the sum of $D_{ji}$ over the rows $j$ of its layer that come before~$i$. For every order, $\log(2-e-T)$ is a concave function of the numbers $D_{ji}$ of this layer and does not increase in any of them; the same is true for the mean. So on the set given by $0\le D_{ji}\le1$ and $\sum_jD_{ji}\le f$ its minimum is attained at a point with the entry $f$ and zeros if $f\le1$, and with one entry $1$, one entry $f-1$ and zeros if $f>1$. (If the layer is too small, add rows with $D_{ji}=0$.) In the first case one given row is before $i$ with probability~$\frac12$. In the second case row $i$ is the first or the last of three rows with probability $\frac13$ each, and exactly one given row is before it with probability~$\frac16$. This gives $\Gamma(e,f)$; if $f>1$, then $e<1$, so all logarithms are defined.

\emph{(b), the layers.} Remove from the set of all rows those rows $i$ for which the sum of $D_{ji}$ over the present set is at most~$k$, all at once, and repeat this with the remaining rows. By assumption the process ends with the empty set. The rows removed together form a layer, and the layers are filled in the opposite order, those removed last first. When row $i$ was removed, the present set consisted of its own layer and the layers filled before it. So $e_i+f_i\le k$.

\emph{(b), the bound.} By (a) with $M=\emptyset$ it is enough that $\Gamma\ge\ell$ on the triangle $e,f\ge0$, $e+f\le k$, for the linear function
\[
\ell(e,f)=\log2-\frac ek\bigl(\log2-\log(2-k)\bigr)-\frac fk\bigl(\log2-g(k)\bigr).
\]
The two functions agree at the corners $(0,0)$, $(k,0)$ and $(0,k)$. For $k\le1$ the function $\Gamma$ is concave on the triangle, and this proves the claim. Let $k>1$. Then $\Gamma$ is continuous, and concave on each of the two parts $f\le1$ and $f\ge1$ of the triangle. Their other corners are $(0,1)$ and $(k-1,1)$. At $(0,1)$ the claim is $g(k)\le(1-\frac k2)\log2$. There is equality for $k=1$, $g$ is concave on $[1,2)$, and its slope at $1$ is $-\frac5{12}<-\frac12\log2$. At $(k-1,1)$ put $u=k-1$ and multiply by $6k$; the claim becomes
\[
h(u)=(2+3u)\log(2-u)+(1-3u)\log(1-u)-2\log2\ \ge\ 0\qquad(0<u<1).
\]
Here $h(0)=0$, $h'(0)=3\log2-2>0$, and
\[
h''(u)=\frac3{1-u}-\frac3{2-u}+\frac2{(1-u)^2}-\frac8{(2-u)^2}\ \ge\ 0,
\]
because $2-u\ge2(1-u)$. So $h\ge0$.\pmark

By (b), $\IT(G)\ge2d^n$ if
\[
E\,\log\frac2{2-k}+F\,\bigl(\log2-g(k)\bigr)\ \le\ k\,(n-1)\log2 .
\]
This inequality is a rearrangement of~(b) and is not stated in Lean. So a few rows may be blocked more than others. If all $c_i\le k$, there is one layer, and only the mean of the $c_i$ matters: the bound of~(b) grows faster than $d^n$ if the mean is at most $1.55$, $1.43$, $1.28$, $1.08$ for $k=1.6$, $1.7$, $1.8$,~$1.9$.

\subsection*{3.1\quad One layer}

\thm{3.1}{two_mul_pow_le_of_sum_link_le, pow_mul_exp_le_of_sum_link_le}If $c_i\le1.47$ for every row $i$, then $\IT(G)\ge2d^n$, for all $n$ and $d$. More generally, if $1\le c<2$ and $c_i\le c$ for every row $i$, then $\IT(G)\ge e^{g(c)\,n}\,d^n$, and $g(c)>0$ for $c\le1.58$.\upr

The ring has $c_i=2$. The hypothesis holds, for example, if every row is linked to at most $r$ others and no label has more than $1.47\,d/r$ neighbours in a single row.

\pf Take all rows as one layer in Theorem~A(a), with $M=\emptyset$. Then $e_i=0$ and $f_i=c_i$, and $\Gamma(0,c_i)\ge g(c)$, since $g$ decreases. This is the second statement; $6\,g(1.58)=\log(4\cdot0.42^2\cdot1.42)>0$. For the first, $n\le7$ is Lemma~2.1. For $n\ge8$ we need $8\,g(1.47)\ge\log2$, that is, $1.06^{8}\cdot1.53^{4}\ge8$. The left side is $8.73\ldots$\pmark

The proof in Lean is a direct one, without Theorem~A, and the Lean version of the second statement assumes that the degrees are at most~$d$.

\lead{Smaller caps.} If all $D_{ji}\le\kappa$, the minimum in the proof of Theorem~A(a) is at a point with as many entries $\kappa$ as possible and one remainder. With one layer this gives $\IT(G)\ge2d^n$ for
\begin{center}\small\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccccc@{}}\toprule
all $D_{ji}\le$&$1$&$\frac12$&$\frac13$&$\frac14$&$\frac18$\\
all $c_i\le$&$1.47$&$1.52$&$1.55$&$1.56$&$1.58$\\\bottomrule\end{tabular}\end{center}
All columns were checked with exact fractions. In Lean is a slightly weaker form of the second column, with $1.5$ (\lean{two_mul_pow_le_of_link_le_half}).

\thm{3.2}{core, core_seven}Let $M$ be a nonempty set of rows, the \emph{core}, with $\IT(M)\ge2d^{|M|}$. For every row $i\notin M$ let $e$ be the sum of $D_{ji}$ over $j\in M$ and $f$ the sum over the other $j\notin M$. Suppose that always $e+f<2$ and
\begin{align*}
(2-e)(2-e-f)&\ge1&&\text{if }f\le1,\\
(2-e)^2(2-e-f)^2(1-e)(3-e-f)&\ge1&&\text{if }f>1.
\end{align*}
Then $\IT(G)\ge2d^n$.\upr

\pf Take the rows outside $M$ as one layer in Theorem~A(a). The conditions say that $\Gamma(e,f)\ge0$.\pmark

By Lemma~2.1 the core can consist of any one to seven rows, with any conflicts among them (\lean{core_seven}). It can also be any system from a class of Table~1.1. If $e=0$, the condition is $f\le1.58$; for $e=\frac14$ it is satisfied for $f\le1.21$, for $e=\frac12$ for $f\le\frac56$, and for $e=1$ only for $f=0$. By Theorem~A(a) it is enough that the sum of the numbers $\Gamma(e_i,f_i)$ is not negative, and there may be several layers after the core. With layers of single rows $f=0$ and the condition is $e\le1$; this is the criterion with the numbers $D_j$ in Theorem~8.8 of \cite{CP}.

\subsection*{3.2\quad Layers of single rows: the theorem of Lin and Mudrock}

Let $M_{ij}=d\max(D_{ij},D_{ji})$. By K\H onig's theorem the conflicts between the rows $i$ and $j$ are a union of $M_{ij}$ matchings, which we may extend to perfect ones, since this only adds conflicts. So $G$ is a cover, in the sense of DP-colouring, of the multigraph that has the rows as vertices and $M_{ij}$ edges between $i$ and~$j$. Let $q$ be the number of its edges, and suppose that the rows can be ordered such that each has at most $kd$ edges to the rows before it, with $1\le kd<2d$. Then
\begin{equation}
\IT(G)\ \ge\ (2d)^n\Bigl(\frac{2-k}2\Bigr)^{q/(kd)} \tag{3.2}
\end{equation}
by \cite[Theorem~1]{LM}, and slightly more with rounding to integers. The proof there chooses greedily in this one order: if $a_i\le kd$ is the number of edges from row $i$ to the rows before it, then $\IT(G)\ge\prod_i(2d-a_i)$. Since the logarithm is concave and $\sum_ia_i=q$, the worst case is that all $a_i$ are $0$ or~$kd$, up to rounding.

In our setting this is the case of Theorem~A in which every layer is a single row: then $F=0$, $e_i\le a_i/d\le k$ and $E\le q/d$, so (b) gives (3.2), and (a) gives the product. The condition on the sets $A$ in~(b) is their condition on the degeneracy, for links that may differ in the two directions, and the linear bound in terms of a total number of links is theirs too. Theorem~A adds the random order inside a layer.

If $D_{ij}=D_{ji}$ for all pairs, the layers are never worse than~(3.2) with the same~$k$. Every pair of rows inside a layer is then counted twice in $F$ and every other pair once in~$E$, so $E+\frac12F=q/d$, and $2g(k)\ge\log(4-2k)$, because $3-k\ge4-2k$ for $k\ge1$. For $k>1$ and $F>0$ the bound of~(b) is larger. It is not always larger than the product $\prod_i(2d-a_i)$ for the best order. A mean over orders cannot be, so Theorem~A gives a better estimate of the greedy product, not another way to count.

\lead{What this says about Theorem~3.1.} For $k=1$, (3.2) gives $2d^n$, as $q\le(n-1)d$; compare \cite[Theorem~8.8]{CP}. Now let $\sum_jM_{ij}\le cd$ for all $i$, with $c<2$. Then $a_i\le cd$ and $q\le\frac12cdn$. In the worst case half of the $a_i$ are $0$ and half are~$cd$, so
\[
\IT(G)\ \ge\ (4-2c)^{n/2}\,d^n .
\]
If $D_{ij}=D_{ji}$ for all pairs, this is a bound under the hypothesis of Theorem~3.1. It is larger than $2d^n$ for $c=1.47$ and $n\ge24$, since $1.06^{12}>2$, and for every $c<\frac32$ if $n$ is large. For odd $n$ one $a_i$ in the worst case is $\frac12cd$, and $1.06^8\cdot1.265>2$ gives $2d^n$ also for odd $n\ge17$. So this part of Theorem~3.1 is contained in the theorem of Lin and Mudrock, and needs no random order. Not contained are the general case, in which only the numbers $D_{ji}$ into row~$i$ are bounded, the bound $2d^n$ for small~$n$, and the range $\frac32\le c\le1.58$. In the same way one fixed order gives the part of Theorem~3.2 in which $D_{ij}=D_{ji}$ for all $i,j\notin M$ and all rows outside $M$ satisfy $e_i\le e$ and $f_i\le f$ with $(2-e)(2-e-f)\ge1$.

In the other direction, (3.2) applies to systems with large sums $c_i$ in some rows, where Theorem~3.1 says nothing. An example is a path of rows with $D_{ij}=1$ for neighbouring rows, so $c_i=2$ for the inner rows: there $k=1$, and the bound is $2d^n$. On the other hand, let $n=32$ and $d=20$, with one conflict between every two rows. Then $c_i=1.55$ for all rows. Here (3.2) gives $0.9^{16}d^n<0.19\,d^n$, the product for one order gives $47\,d^n$, and Theorem~3.1 gives $2.3\,d^n$.

\lead{The limit of the method.} If all $D_{ji}$ are equal to $c/(n-1)$, all orders give the same product in (3.1) with $M=\emptyset$, and $\frac1n\log\prod(2-S_i)$ tends to $\frac1c\int_0^c\log(2-u)\,du$, which is negative for $c\ge1.74$. More generally, let $D_{ij}=D_{ji}$ for all pairs. Then $\sum_iS_i=\frac12\sum_ic_i$ for every order. If the mean of the $c_i$ is at least~$2$, the product is at most $1$ for every order, by the inequality between the arithmetic and the geometric mean. So neither Theorem~A with $M=\emptyset$ nor any other choice of the order gives more than $d^n$ there. For the ring the condition in~(b) fails for every $k<2$.

\lead{Comparison.} Theorem~7.1 of \cite{CP} assumes $D_{ji}\le\delta$ for all pairs, with a very small $\delta$, and nothing on the sums $c_i$, which can grow with $n$. Theorem~A assumes bounds for sums and nothing on the single $D_{ji}$. So neither contains the other.

\subsection*{3.3\quad Labels without conflicts}

\thm{3.3}{free_labels, free_labels_two_mul}If at least $d/2$ labels of every row have no conflicts, then $\IT(G)\ge\bigl(\frac65d\bigr)^n$ and $\IT(G)\ge2d^n$.\upr

There is no other condition on the graph. The same bound $Z\ge(\frac65)^n$ holds for systems in which the labels without conflicts have mass at least~$\frac12$ in every row (\lean{free_labels_masses}).

\pf The second bound follows from the first for $n\ge4$, since $(\frac65)^4>2$, and for $n\le3$ it is Lemma~2.1. We take a system and divide all masses by~$2$. So the labels $a$ of a row have probabilities $x_a$, the \emph{free} labels, those without conflicts, have probability at least $\frac14$ in each row, and every label has load at most~$\frac12$. We show that a random choice is without conflict with probability at least $(\frac35)^n$.

\emph{Factors.} Let $b$ give every label a factor $b_v\in[0,1]$, with $b_v=1$ for free labels. For a set $S$ of rows let $W_S(b)$ be the mean of the product of the factors $b_v$ of the chosen labels and $1-t_{vw}$ of the chosen pairs, over a random choice in the rows of~$S$. For a label $u$ let $b^u$ be the factors $b_v(1-t_{uv})$, and let $s$ be the load of $u$ from the rows of~$S$. We claim
\begin{equation}
W_S(b^u)\ \ge\ \tfrac18\,W_S(b),\qquad W_S(1^u)\ \ge\ e^{-3s}\,W_S(1). \tag{3.3}
\end{equation}
Give the factors $1-t_{uv}$ to the labels of one row after another. Let $j$ be the next row, $s_j$ the load of $u$ from it, $b$ the present factors, and $K=W_{S\setminus j}(b)$. Choose the label $a$ of row $j$ last. Then $W_S(b)=\sum_ax_aX_a$ with $X_a=b_aW_{S\setminus j}(b^a)\le K$, and $X_a=K$ if $a$ is free. The new factors change the sum to $\sum_ax_a(1-t_{ua})X_a$, so the loss is at most $s_jK$. Suppose that $X_a\ge\kappa K$ for all~$a$. As the free labels keep their terms, at least $\bigl(\frac14+\kappa(\frac34-s_j)\bigr)K$ remains. So the sum falls at most by the factor
\[
1+\frac{s_j}{\frac14+\kappa(\frac34-s_j)}\,.
\]
For $\kappa=0$ this is $1+4s_j\le e^{4s_j}$. All rows together cost at most $e^{4s}\le e^2<8$, which is the first bound. For the second start with $b=1$. When row $j$ is due, its labels still have the factor~$1$, so the first bound allows $\kappa=\frac18$. Now the factor is $1+\frac{8s_j}{11/4-s_j}\le1+3s_j+\frac92s_j^2\le e^{3s_j}$, because $(3+\frac92s)(\frac{11}4-s)\ge8$ for $0\le s\le\frac12$.

\emph{Two orders.} Add the rows one after another in some order. For a label $a$ of row $i$ let $s^-_a$ and $s^+_a$ be its loads from the rows before and after~$i$. By (3.3) row $i$ multiplies the probability at least by $g_i^-=\sum_ax_ae^{-3s^-_a}$, and in the reverse order by $g_i^+=\sum_ax_ae^{-3s^+_a}$. So the square of the probability is at least $\prod_ig_i^-g_i^+$. By the Cauchy--Schwarz inequality, and as $s_a^-+s_a^+$ is at most $\frac12$, and $0$ for free labels,
\[
g_i^-g_i^+\ \ge\ \Bigl(\sum_ax_ae^{-\frac32(s_a^-+s_a^+)}\Bigr)^{2}\ \ge\ \bigl(\tfrac14+\tfrac34e^{-3/4}\bigr)^2\ >\ \bigl(\tfrac35\bigr)^2.
\]
Multiply over the $n$ rows and take the square root.\pmark

\stitle{4}{Rows with one or two partners}

A \emph{partner} of a row is another row linked to it. Call a row of $G$ \emph{simple} if at least one of the following holds:
\entry{(a)}{it can be split into two halves of $d$ labels such that, within each half, the sets of neighbours in other rows are nested by inclusion;}
\entry{(b)}{it has at most one partner;}
\entry{(c)}{it has exactly two partners, with at most $d^2$ conflicts to each of them.}

\thm{4.1}{simple_rows}If all rows of $G$ but at most seven are simple, then $\IT(G)\ge2d^n$.\upr

For rows of kind (a) alone this is Theorem~8.4 of \cite{CP}. The graph on the exceptional rows is arbitrary, and so are their links to the simple rows. For rows of kinds (b) and (c) alone, the theorem follows from two steps of science-prince, who deletes such rows one after another \cite[\lean{PROGRESS.md}, Sections~2 and~3]{SPa}, and Lemma~2.1.

\lead{Simple rows of a system.} In a system we call a row simple if it consists of two halves of mass $1$ that are nested, or has at most one partner, or has exactly two partners with conflict mass at most $1$ to each. A half is \emph{nested} if its labels can be ordered such that $t_{pv}$ does not increase along the order, for all labels $v$ of all other rows at once. For a graph this is (a), (b), (c).

\lead{Averaging a row.} Let $i$ be a simple row, and for a label $v$ of another row let $r_v=\sum_pm_pt_{pv}$, over the labels $p$ of row $i$; so $r_v\le1$. Replace row $i$ by two labels $A,B$ of mass $1$, with conflicts of the following strengths $a_v$ and $b_v$ with $v$:
\begin{center}\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}\toprule
\textsf{\textbf{Row $i$}}&$a_v$&$b_v$\\\midrule
two nested halves&mean of $t_{pv}$ over the first half&mean of $t_{pv}$ over the second half\\
at most one partner&$r_v/2$&$r_v/2$\\
two partners $j$, $k$&$r_v$ on row $j$, $0$ on row $k$&$0$ on row $j$, $r_v$ on row $k$\\\bottomrule
\end{tabular}\end{center}
A row that is simple for several reasons may be treated by any of them. In all cases
\begin{equation}
a_v+b_v=r_v,\qquad a_v,b_v\in[0,1].\tag{4.1}
\end{equation}

\stmt{LEMMA 4.2}The result is a system, $Z$ does not increase, and every other simple row stays simple.\upr

\pf \emph{Loads.} By (4.1) the load of a label $v$ of another row does not change. In the nested case, the load of $A$ is the mean of the loads of the labels in the first half, so at most $1$. In the other cases it is half the conflict mass of row $i$ and its partner, at most $1$, or the conflict mass of row $i$ and row $j$, at most $1$ by assumption. The same holds for $B$.

\emph{Count.} Fix a label in every other row. In the nested case, the functions $p\mapsto1-t_{pv}$ on the first half, for the chosen labels $v$, are all monotone in the same direction. By Chebyshev's sum inequality the mean of their product is at least the product of their means, $\prod(1-a_v)$. With the same for the second half, the contribution of row $i$ was at least $\prod(1-a_v)+\prod(1-b_v)$, which is the new one. If row $i$ has one partner and $v$ is the label chosen there, the contribution was $2-r_v$, and it is $2(1-r_v/2)$ now. With two partners and chosen labels $v$, $w$ there, it was
\[
\sum_pm_p(1-t_{pv})(1-t_{pw})\ \ge\ 2-r_v-r_w ,
\]
and it is $(1-r_v)+(1-r_w)$ now.

\emph{Other rows.} Let $j$ be another simple row. By (4.1) its conflict mass with row $i$ does not change, and nothing else changes for it. So its partners and its conflict masses stay the same. Suppose that $j$ has a nested half, and let $x$ come before $x'$ in its order, so that $t_{xv}\ge t_{x'v}$ for all $v$. The numbers $a_x$ and $b_x$ are $0$, or $r_x$, or $r_x/2$, or means of $t_{px}$ over a half of row $i$, for all labels $x$ of row $j$ in the same way. So $a_x\ge a_{x'}$ and $b_x\ge b_{x'}$, and the half stays nested in the same order.\pmark

\lead{Proof of Theorem 4.1.} Average all simple rows, one after another. By Lemma~4.2 this is possible, and at the end every simple row consists of two labels of mass $1$. Only now delete such rows by Lemma~2.2, one after another, until at most seven rows are left; keep at least one row. Lemma~2.1 gives $Z\ge2$.\pmark

The order matters if there are rows of kind (a). Deleting such a row links all its partners with each other, so a row that is not yet averaged could get a third partner. After all rows are averaged this does no harm, because Lemma~2.2 has no condition on partners. If a row with two partners is deleted, each of the two loses one partner and gains at most one.

\lead{Not covered.} A row with two partners and more than $d^2$ conflicts to one of them is not simple by (c). If all degrees are exactly $d$, a row has $2d^2$ conflicts, and (c) says that exactly half of them go to each partner. Some rows of this kind can still be deleted. science-prince \cite{SPa} proves for systems that each of the following deletions, with suitable new conflicts between the partners left over, gives a system again and does not increase $Z$:
\entry{(i)}{a row with at most one partner (\lean{PROGRESS.md});}
\entry{(ii)}{a row with two partners and conflict mass at most $1$ to each (\lean{PROGRESS.md});}
\entry{(iii)}{two or three consecutive rows of a path in the graph of rows, each with exactly two partners, if the two outer partners are different; the conflict masses are arbitrary (\lean{PROGRESS.md}, \lean{three-internal});}
\entry{(iv)}{a row with two partners, if $2X+Y\le2$, where $X\ge Y$ are the largest loads that a label of the one and of the other partner has from this row (\lean{single-ear-masked}). For example, $X\le\frac23$ is enough. The conflict mass to one partner can then be larger than $1$; an example there has the masses $\frac43$ and $\frac23$.}
If such deletions, one after another, lead from $G$ to a system with one to seven rows, then $\IT(G)\ge2d^n$ by Lemma~2.1. This only combines the cited results. The conditions refer to the system at the moment of the deletion.

\subsection*{4.1\quad Nested rows: a larger count, and single labels}

If whole rows are nested, and not only their halves, the count is much larger than $2d^n$.

\thm{4.3}{nested}Suppose that in every row, of any two labels one has all neighbours of the other in other rows. Then $\IT(G)\ge(\sqrt2\,d)^n$.\upr

\pf Choose the labels at random and let $p_{ij}$ be the probability of a conflict between the rows $i$ and~$j$. We show that there is no conflict with probability at least $\prod_{i<j}(1-p_{ij})$, as if the pairs of rows were independent. Replace one row after another by a single label, whose strength with $v$ is the mean of $t_{pv}$ over the labels $p$ of the row. As in the proof of Lemma~4.2, but with the whole row in place of a half, the probability does not increase by Chebyshev's inequality, and the other rows stay nested. At the end the strengths are the numbers $p_{ij}$. Since $1-p\ge2^{-2p}$ for $0\le p\le\frac12$, and $\sum_{i<j}p_{ij}\le\frac n4$, the probability is at least $2^{-n/2}$, and $\IT(G)\ge(2d)^n2^{-n/2}$.\pmark

The proof gives $Z\ge2^{\,n-e/2}$ for systems with nested rows and conflict mass~$e$ (\lean{nested_masses}).

In general a single label can lie in fewer than $d^{n-1}$ independent transversals \cite[Theorem~10.1]{CP}. With two exceptional rows and otherwise nested halves this does not happen.

\thm{4.4}{single_label}Let $r$ and $r'$ be rows, and let every other row consist of two halves of $d$ labels with nested neighbourhoods. Then every label of $r$ lies in at least $d^{\,n-1}$ independent transversals.\upr

So (10.1) below holds for such a row~$r$. The rows $r$ and $r'$ may be equal; then there is only one exceptional row.

\pf Use masses. Fix a label $u$ of row $r$, and average the rows with nested halves as in Lemma~4.2. The count of the choices with $u$ does not increase, and now these rows form a set $S$ of rows with two labels of mass~$1$. All loads are at most~$1$. We need two bounds for the count $Z_u$ of the choices in the other rows, with the conflicts with~$u$. Both hold for every label $u$, also of a further row, whose load from the rows considered is at most~$1$.

\emph{Without $r'$: $Z_u\ge1$.} We use induction on $|S|$; for $S=\varnothing$ the count is~$1$. Let $F$ be the count for $S$ without the conflicts with~$u$. For a label $a$ of a row $j\in S$ let $X_a$ be the part of the choices that contain~$a$. By induction, for $S\setminus j$ and the label $a$, $X_a\ge1$. The two labels of row $j$ have $X_a+X_{a'}=F$, so $F\ge2$ and $X_a\le F-1$. Let $s\le1$ be the sum of the strengths $t_{ua}$, which is the load of~$u$. The union bound gives
\[
Z_u\ \ge\ F-\sum_at_{ua}X_a\ \ge\ F-s(F-1)\ \ge\ 1 .
\]

\emph{With $r'$.} Give the labels $c$ of $r'$ also factors $b_c\in[0,1]$, and put $\mu=\sum_cm_cb_c$. We claim $Z_u\ge\mu-1$, again by induction on~$|S|$. For $b=1$ we have $\mu=2$, which proves the theorem. Let $\ell$ be the load of $u$ from $r'$, and $s\le1-\ell$ that from~$S$. With $b'_c=b_c(1-t_{uc})$ we have $\mu'=\sum_cm_cb'_c\ge\mu-\ell$. If $S=\varnothing$, then $Z_u=\mu'\ge\mu-1$. Otherwise let $F$ be the count for $S$ and $r'$ with the factors $b'$, without the conflicts between $u$ and~$S$. By the first bound, applied to the labels of $r'$, $F\ge\mu'$. For a label $a$ of a row of $S$ the induction hypothesis, with $a$ in place of $u$ and the factors $b'$, gives $X_a\ge\mu'-1$, so $X_a\le F-\mu'+1$. Hence
\[
Z_u\ \ge\ F-s(F-\mu'+1)\ \ge\ \mu'-s\ \ge\ \mu-\ell-s\ \ge\ \mu-1 .
\]
This completes the induction.\pmark

\stitle{5}{Twin halves}

A \emph{twin half} of a row is a set of $d$ labels of the row that all have the same neighbours in the other rows.

\wthm{5.1}Let every row of $G$ in a set $J$ have a twin half, and choose one in each. Let $t$ be the number of pairs of chosen halves that are completely joined to each other, and let $k$ be the number of rows outside $J$. If $k+t\le7$, then $\IT(G)\ge2d^n$.\upr

Theorem~5.4 of \cite{CP}, verified in Lean, treats the case $t=0$, $k\le2$. It also allows more rows outside $J$ if dense links connect them to at most two groups, so neither theorem contains the other.

\pf We work with graphs with masses. A twin half now has mass $1$. If some label of one chosen half is in conflict with some label of another, then the two halves are completely joined, since both consist of twins. In that case the load of their labels is used up.

\emph{Joined pairs.} Let the chosen halves $A_r$, $A_s$ be completely joined, and let $B_r,B_s$ be the other halves of these rows. Replace both rows by the single row $B_r\cup B_s$, and forget the conflicts between $B_r$ and $B_s$. A choice in the new graph that uses a label of $B_r$ can be completed by every label of $A_s$, and one that uses a label of $B_s$ by every label of $A_r$. These sets have mass $1$, and different choices give different completions. So $Z$ does not increase; this is Lemma~6.1 of \cite{CP}. The other chosen halves have no conflicts with $A_r$ or $A_s$, so they stay twin halves. After $t$ such steps there are $k+t\le7$ rows without a chosen half, and no two chosen halves are in conflict.

\emph{Removing a row.} Let $r$ be a row with the chosen half $A$ and the other half $B$, and suppose that there is another row. Let $S$ be the set of common neighbours of the labels of $A$ in other rows. Its mass is at most $1$. A label $y\in S$ is in conflict with all of $A$, which has mass $1$, so $y$ has no other neighbours. Delete row $r$, and replace every $y\in S$ by labels $(y,h)$, $h\in B$, of mass $m_ym_h$ in the row of $y$. Join $(y,h)$ to the neighbours of $h$ outside the row of $y$ (Figure~5.1). These neighbours are not in $S$. All rows still have mass $2$.

\emph{Loads.} The load of $(y,h)$ is at most that of $h$. Let $z\notin S$ be a label of another row, and let $b_z$ be the mass of its neighbours in $B$. It loses $b_z$ by the deletion and gains at most $\sum_{y\in S}m_y\,b_z\le b_z$.

\emph{Count.} Choose a label in every row other than $r$, in the old graph, with no two in conflict. Let $q$ be the number of chosen labels in $S$, and let $F$ be the mass of the labels of $B$ that are not in conflict with a chosen label; no label of $B$ is in conflict with a label of $S$. In the old graph, row $r$ contributes $1+F$ if $q=0$, and $F$ if $q\ge1$. In the new graph every chosen $y\in S$ is replaced by a label $(y,h)$, where $h$ must be one of the labels counted in $F$, independently for the different $y$. The contribution is $F^q$, which is $1$ for $q=0$. Since $0\le F\le1$, the count does not increase.

\emph{The other chosen halves.} They are disjoint from $S$, since they are not in conflict with $A$. So their labels are not replaced. Twins remain twins: labels in one row with the same neighbours in $B$ are joined to the same new labels. New conflicts always involve a new label, so no two chosen halves get in conflict.

So we can remove all rows with a chosen half, except that we keep one row if $k+t=0$. At most seven rows are left, and Lemma~2.1, for graphs with masses, gives $Z\ge2$.\pmark

\fig{5.1}{\begin{tikzpicture}[x=1cm,y=1cm]
\tikzset{half/.style={minimum width=15mm,minimum height=7mm,inner sep=0pt,font=\small}}
\node[half,fill=jade,text=white] (A) at (0,0) {$A$};\node[half,fill=sea] (B) at (1.5,0) {$B$};
\node[half,fill=jade!30] (S) at (0,1.7) {$S$};\node[half,fill=sea] (R) at (1.5,1.7) {};
\node[half,fill=sea,minimum width=30mm] (T) at (4.4,.85) {$z$};
\foreach \a in {-.4,0,.4}{\foreach \b in {-.4,0,.4}{\draw[jade,line width=.5pt] ([xshift=\a cm]A.north)--([xshift=\b cm]S.south);}}
\draw[clay,line width=.7pt] (B.east)--(T.west);
\draw[ink,line width=.8pt,-{Stealth[length=5pt]}] (6.5,.85)--(7.4,.85);
\node[half,fill=jade!30] (S2) at (8.6,1.7) {$S\times B$};\node[half,fill=sea] (R2) at (10.1,1.7) {};
\node[half,fill=sea,minimum width=30mm] (T2) at (11.4,0) {$z$};
\draw[clay,line width=.7pt] (S2.south)--(T2.north west);
\end{tikzpicture}}{Removing a row with a twin half $A$. The labels of $S$ have no conflicts except with $A$. They take over the conflicts of $B$.}

\stitle{6}{Subdivided graphs of rows}

\wthm{6.1}Let $H$ be a connected multigraph without loops, with $k$ vertices and $m$ edges. Replace every edge of $H$ by a path of length at least $2$; the lengths may differ. Let the graph of rows of $G$ be contained in the resulting graph, which has $n$ vertices. Then $\IT(G)\ge2d^n$, and if $m\ge k+1$, then
\[
\IT(G)\ \ge\ 2^{\,m-k}\,d^n .
\]\upr

There is no condition on the degrees in $H$ or on the number of its cycles. If $H$ is not connected, multiply the bounds for its components. A loop of $H$ is allowed if its path has length at least $4$, since a new vertex in the middle of the path turns it into two parallel edges, each replaced by a path of length at least $2$.

If $m\le k$, the graph of rows has at most one cycle. The bound $2d^n$ is then due to science-prince \cite{SPa}; it also follows from Theorem~6.2 of \cite{CP}, since removing one row leaves a forest. So let $m\ge k+1$. We work with $Z$ and show $Z\ge2^{m-k}$. All logarithms are natural.

\lead{Step 1: segments.} Every path of length at least $2$ can be divided into segments of lengths $2$ and $3$. We count the dividing points as vertices of $H$. This increases $k$ and $m$ by the same number. So we may assume that all paths have length $2$ or $3$. The $k$ rows at the vertices of $H$ are the \emph{outer} rows, the rest are \emph{inner} rows. An edge $e$ of $H$ has one or two inner rows.

Choose the labels $x_i$ of the outer rows $i$ independently, with probabilities proportional to the masses. For an edge $e$ at $i$ let $s_{ie}=s_{ie}(x_i)$ be the mass of the conflicts of $x_i$ in the inner row of $e$ next to $i$. Then $\sum_es_{ie}\le1$. Let $K_e$ be the total mass of the choices in the inner rows of $e=ij$ that have no conflict with each other or with $x_i$, $x_j$. Then
\begin{equation}
Z=2^k\,\E\prod_eK_e .\tag{6.1}
\end{equation}
Put $\alpha_{ie}=\E s_{ie}$, and for $e=ij$ put $A_e=\alpha_{ie}+\alpha_{je}$ and $\omega_e=\frac12\max(0,A_e-1)\le\frac12$. For a segment of length $2$ we have $A_e\le1$, since the conflict mass at its inner row is $2A_e\le2$.

For a segment of length $3$ with $A_e\le1$ put $w=1-A_e$ and $D_{ie}=\frac12s_{ie}\min(w,1-s_{ie})$. For all other segments put $D_{ie}=0$.

\stmt{LEMMA 6.2}With $\varphi_e(s,t)=2-s-t+\omega_est$ we have $K_e\ge\varphi_e(s_{ie}+D_{ie},\,s_{je}+D_{je})$ for $e=ij$.\upr

\pf Write $s=s_{ie}$, $t=s_{je}$, $\alpha=\alpha_{ie}$, $\beta=\alpha_{je}$. For length $2$, $K_e\ge2-s-t$ by the union bound. For length $3$ let $M$ be the conflict mass between the two inner rows. The loads in these rows give $2\alpha+M\le2$ and $2\beta+M\le2$, so $M\le2-A_e$. The labels left over by $x_i$ and $x_j$ in the inner rows have masses $2-s$ and $2-t$, so
\[
K_e\ \ge\ (2-s)(2-t)-\min(M,2-s,2-t),\qquad(2-s)(2-t)=2-s-t+1+(1-s)(1-t).
\]
If $A_e>1$, use $M\le2-A_e$. Then $K_e\ge2-s-t+(1-s)(1-t)+(A_e-1)\ge2-s-t+\omega_est$.

Let $A_e\le1$, and by symmetry $s\ge t$. The difference $(2-s-t)-K_e$ is at most $\min(M,2-s)-1-(1-s)(1-t)$, hence at most
\[
t(1-s)\qquad\text{and at most}\qquad w-(1-s)(1-t).
\]
The first number is at most $s(1-s)$ and at most $t(1-t)$. If $1-s\le w$, it is at most $wt$. If $1-s>w$, the second number is at most $w-w(1-t)=wt$. Since $wt\le ws$, the difference is at most each of $s(1-s)$, $ws$, $t(1-t)$, $wt$, and so at most $D_{ie}+D_{je}$.\pmark

\lead{Step 2: every outer row selects at most one edge.} Put $r_{ie}=D_{ie}/(1-s_{ie})$, and $r_{ie}=0$ if $s_{ie}=1$. Then $0\le r_{ie}\le\frac12$ and $1-s_{ie}-D_{ie}=(1-s_{ie})(1-r_{ie})$. Given $x_i$, let row $i$ select the edge $e$ with probability $s_{ie}$, and no edge with probability $1-\sum_es_{ie}$. Let $\varepsilon_{ie}$ be $1$ if $e$ is selected and $0$ otherwise. We claim
\begin{equation}
\E\prod_eK_e\ \ge\ \E\Bigl[\,\prod_i\prod_{e:\,\varepsilon_{ie}=0}(1-r_{ie})\ \prod_{e=ij}\varphi_e(\varepsilon_{ie},\varepsilon_{je})\Bigr].\tag{6.2}
\end{equation}
By Lemma~6.2 it is enough to replace the numbers $s_{ie}+D_{ie}$ by the selections of row $i$, one row $i$ after another. When row $i$ is treated, each factor that belongs to an edge $e$ at $i$ has the form $c_e(1-z_e(s_{ie}+D_{ie}))$ with $c_e\ge1$ and $z_e\in[0,1]$, because the other argument $\tau$ of $\varphi_e$ is in $[0,1]$, $c_e=2-\tau$ and $c_ez_e=1-\omega_e\tau$. As $H$ has no loops, $c_e$ and $z_e$ do not depend on row $i$. So we need
\[
\prod_e(1-z_es_{ie}-z_eD_{ie})\ \ge\ \E\Bigl[\prod_{e:\,\varepsilon_{ie}=0}(1-r_{ie})\prod_{e:\,\varepsilon_{ie}=1}(1-z_e)\ \Big|\ x_i\Bigr].
\]
Both sides are affine in each $z_e$, so we may assume that $z_e=1$ for $e$ in a set $T$ and $z_e=0$ otherwise. The left side is then $\prod_{e\in T}(1-s_{ie})(1-r_{ie})$. On the right a selection in $T$ gives $0$. All other selections, of total probability $1-\sum_{e\in T}s_{ie}\le\prod_{e\in T}(1-s_{ie})$, give at most $\prod_{e\in T}(1-r_{ie})$. This proves (6.2).

\lead{Step 3: a sum over matchings.} Given that row $i$ selects $e$, let $\kappa_{ie}$ be the mean of $\prod_{f\ne e}(1-r_{if})$, and given that it selects nothing, let $\kappa_i$ be the mean of $\prod_f(1-r_{if})$; for events of probability $0$ let these numbers be $1$. All of them are in $(0,1]$. Put $\delta_i=1-\sum_e\alpha_{ie}\ge0$. The right side of (6.2) is
\[
S=\sum\ \prod_{i\text{ selects }e}\kappa_{ie}\alpha_{ie}\ \prod_{i\text{ selects nothing}}\kappa_i\delta_i\ \prod_{e=ij}\varphi_e(\varepsilon_{ie},\varepsilon_{je}),
\]
where the sum runs over all ways to select at most one edge at every outer row. The values of $\varphi_e$ are $2$, $1$ and $\omega_e$ if zero, one and two ends of $e$ select it. We bound $S$ from below with stable polynomials, by the method of Gurvits \cite{Gu,LaS}. A polynomial with real coefficients is \emph{stable} if it is not $0$ when all variables have positive imaginary part.

\stmt{LEMMA 6.3}Let $P$ be a stable polynomial with nonnegative coefficients, affine in each of two variables $x$ and $y$. Let $P'$ be the coefficient of $z$ after both are replaced by $z$. Then $P'$ is stable or $0$. Let $0<p<1$ and fix positive values of the other variables. If $P\ge C\,x^py^{1-p}$ for all $x,y>0$, then $P'\ge p^p(1-p)^{1-p}\,C$.\upr

\pf The first claim is standard: stability is kept when two variables are identified, and by the derivative in $z$ and the value at $z=0$, unless the result is $0$. For the second write $P=a+bx+cy+gxy$. Stability gives $ag\le bc$; this holds for the positive values of the other variables by continuity. We may assume $C>0$. Put $x=\varrho y$ and choose the best $y$:
\[
C\varrho^p\ \le\ b\varrho+c+2\sqrt{ag\varrho}\ \le\ (\sqrt{b\varrho}+\sqrt c)^2\qquad(\varrho>0).
\]
So $b,c>0$. For $\varrho=cp^2/(b(1-p)^2)$ this gives $C\le(b/p^2)^p(c/(1-p)^2)^{1-p}$. By the inequality of the weighted means, $P'=b+c\ge(b/p)^p(c/(1-p))^{1-p}\ge p^p(1-p)^{1-p}C$.\pmark

\stmt{LEMMA 6.4}Write $\eta(u)=u\log u$ with $\eta(0)=0$. Then
\begin{gather*}
\log S\ \ge\ \sum_{i}\Bigl(\sum_e\alpha_{ie}\log\kappa_{ie}+\delta_i\log\kappa_i\Bigr)+\sum_eF_e,\\
F_e=\begin{cases}w\log2-\eta(w)+\eta(1-\alpha)+\eta(1-\beta),\quad w=1-A_e,&\text{if }A_e\le1,\\ \eta(\alpha)+\eta(\beta)-(A_e-1)\log2&\text{if }A_e>1,\end{cases}
\end{gather*}
where $e=ij$, $\alpha=\alpha_{ie}$, $\beta=\alpha_{je}$.\upr

\pf Consider this as a statement about any numbers $\alpha_{ie}\ge0$ with $\sum_e\alpha_{ie}\le1$ and any $\kappa_{ie},\kappa_i\in(0,1]$. For fixed $\kappa$ both sides, after taking exponentials, are continuous in the $\alpha_{ie}$, also where some $A_e=1$. So we may assume $\alpha_{ie}>0$, $\delta_i>0$ and $A_e\ne1$. Take variables $x_{ie},y_{ie}$ for all pairs of an outer row $i$ and an edge $e$ at $i$, and
\[
P=\prod_i\Bigl(\kappa_i\delta_i+\sum_e\kappa_{ie}\alpha_{ie}x_{ie}\Bigr)\ \prod_{e=ij}\bigl(2y_{ie}y_{je}+y_{ie}+y_{je}+\omega_e\bigr).
\]
The factors of the first kind are stable. For the second kind solve for $y_{je}=-(y_{ie}+\omega_e)/(2y_{ie}+1)$: if $y_{ie}$ has positive imaginary part, then the imaginary part of $y_{je}$ is not positive, because $2\omega_e\le1$. So $P$ is stable.

Now apply Lemma~6.3 to $x_{ie},y_{ie}$ for all pairs $i,e$. Each time we take the terms that contain exactly one of $x_{ie}$ and $y_{ie}$. The final number is $S$, because $y_{ie}$ is missing exactly when row $i$ selects $e$. At the beginning, the weighted means with the weights $\alpha_{ie}$ and $\delta_i$ give
\[
\kappa_i\delta_i+\sum_e\kappa_{ie}\alpha_{ie}x_{ie}\ \ge\ \kappa_i^{\delta_i}\prod_e(\kappa_{ie}x_{ie})^{\alpha_{ie}} .
\]
For $e=ij$ we need the monomial $y_{ie}^{1-\alpha}y_{je}^{1-\beta}$. If $A_e<1$, use the weights $w,\beta,\alpha$ for the terms $2y_{ie}y_{je}$, $y_{ie}$, $y_{je}$. The factor is $(2/w)^w\alpha^{-\alpha}\beta^{-\beta}$. If $A_e>1$, use the weights $1-\alpha$, $1-\beta$, $A_e-1$ for $y_{ie}$, $y_{je}$, $\omega_e=\frac12(A_e-1)$. The factor is $(1-\alpha)^{-(1-\alpha)}(1-\beta)^{-(1-\beta)}2^{-(A_e-1)}$. The steps with Lemma~6.3 contribute $\eta(\alpha)+\eta(1-\alpha)+\eta(\beta)+\eta(1-\beta)$ to the logarithm for each $e$. The sum is the claim.\pmark

\lead{Step 4: the sum of the terms.} First the terms with $\kappa$. By Jensen's inequality for the concave logarithm, applied to the means that define $\kappa_{ie}$ and $\kappa_i$, the terms of row $i$ are together at least
\[
\E\sum_f(1-s_{if})\log(1-r_{if})\ \ge\ -2\log2\ \E\sum_f(1-s_{if})\,r_{if}\ =\ -2\log2\ \sum_f\E D_{if} ,
\]
since $-\log(1-r)\le2r\log2$ for $0\le r\le\frac12$. For a segment with $D\ne0$ we have $D_{ie}\le\frac12ws_{ie}$, so the two ends of $e$ cost at most $w(\alpha+\beta)\log2=w(1-w)\log2$.

Now let $A_e\le1$. By convexity of $\eta$,
\[
F_e\ \ge\ w\log2-\eta(w)+(1+w)\log\frac{1+w}2=(1+w)\log(1+w)-w\log w-\log2 .
\]
Moreover
\begin{equation}
(1+w)\log(1+w)-w\log w\ \ge\ (3w-w^2)\log2\qquad(0\le w\le1).\tag{6.3}
\end{equation}
Indeed, the difference $h$ of the two sides vanishes at $0$ and at $1$, and $h'(1)=0$. Its second derivative $2\log2-\frac1{w(1+w)}$ is increasing, negative near $0$ and positive at $1$. So $h$ is first concave and then convex. On the convex part $h'\le h'(1)=0$, so $h\ge h(1)=0$ there; on the concave part $h$ is at least the smaller of its values at the ends, which are not negative. After paying $w(1-w)\log2$, at least $(3w-w^2-1-w+w^2)\log2=(2w-1)\log2=(1-2A_e)\log2$ is left for the edge $e$. The same holds a fortiori if $D=0$.

If $A_e>1$, then convexity gives $F_e\ge A_e\log\frac{A_e}2-(A_e-1)\log2\ge(1-2A_e)\log2$.

Altogether $\log S\ge\sum_e(1-2A_e)\log2\ge(m-2k)\log2$, because $\sum_eA_e=\sum_i\sum_e\alpha_{ie}\le k$. By (6.1) and (6.2), $Z\ge2^k\cdot2^{m-2k}=2^{m-k}$.\pmark

\stitle{7}{Two colours}

\wthm{7.1}Let every label of $G$ be red or blue, with conflicts only between labels of different colours, and with at least $\frac25d$ labels of each colour in every row. Suppose that no label is in conflict with more than half of the labels of the other colour in any single row. Then
\[
\IT(G)\ \ge\ \max\bigl(2,\ e^{0.0059\,n}\bigr)\,d^n .
\]\upr

The condition on single rows excludes the ring, as it must, since the bound is larger than $2d^n$ for large $n$. Labels may have different weights: we prove the following. In every row choose a label at random, independently, with any probabilities $x_v$ such that every label $v$ is in conflict with labels of total probability at most $\frac12$. Suppose that each colour has probability at least $\frac15$ in every row, and that in any single other row a label is in conflict with at most half of the probability of the opposite colour. Then the probability $P$ of no conflict satisfies $2^nP\ge\max(2,e^{0.0059\,n})$.

\pf For $n\le7$ Lemma~2.1 gives $2^nP\ge2>e^{0.0059\,n}$. Let $n\ge8$.

\emph{Two chances.} In every row $i$ draw a red label $\varrho_i$ and a blue label $\beta_i$, from the conditional distributions, all independent. Draw an arrow $i\to j$ if $\varrho_i$ and $\beta_j$ are in conflict, $i\ne j$. Then give row $i$ the colour red with probability $p_i$, the probability of red in this row, and blue otherwise, independently, and choose $\varrho_i$ or $\beta_i$ accordingly. This gives the right distribution. There is a conflict exactly if some arrow leads from a red to a blue row. So there is none if all rows at which an arrow ends are red, and there is none if all rows at which an arrow starts are blue. Given the labels, let $R$ and $B$ be the probabilities of these two events. If an arrow ends and another one starts at the same row, the events exclude each other; if there is no such row, they are independent. So the conditional probability of no conflict is at least $R+B-RB$.

\emph{The mean of a logarithm.} Put $L=\log(2^n\sqrt{RB})\le n\log2$. As $R+B\ge2\sqrt{RB}$,
\begin{equation}
2^{n-1}P\ \ge\ \E f(L),\qquad f(L)=e^L-2^{-n-1}e^{2L}.\tag{7.1}
\end{equation}
Also $R+B-RB\ge\sqrt{RB}$, so $2^nP\ge\E e^L\ge e^{\E L}$.

For a label $v$ let $s_v$ be the probability of its own colour in its row, and let $z_{vj}\le\frac12$ be the conditional probability, given the opposite colour, that a label of row $j$ is in conflict with $v$. Put $U_v=\prod_j(1-z_{vj})$ over the other rows $j$, and $C(s)=-\log(1-s)/s$. Given $\beta_j=v$, no arrow ends at row $j$ with probability $U_v$. So $\E\log R=\sum_j\log p_j\,\bigl(1-\E U_{\beta_j}\bigr)$, and here $1-p_j=s_v$ for the blue labels $v$ of row $j$. With the same for $B$ we obtain
\[
2\,\E L=\mathcal G-\mathcal A,\qquad \mathcal G=\sum_vx_vC(s_v)U_v,\qquad \mathcal A=-\sum_i\log\bigl(4p_i(1-p_i)\bigr).
\]

\emph{A bound for $\mathcal G$.} Let $q_v=\sum_jz_{vj}$. For a fixed sum $q_v$ and factors with $z_{vj}\in[0,\frac12]$, the product $U_v$ is smallest if all $z_{vj}$ but one are $0$ or $\frac12$. This minimum is a convex, piecewise linear function of $q_v$ with the value $\frac14$ at $1$ and slopes $-\frac12$ and $-\frac14$ on the two sides of $1$. Hence
\[
U_v\ \ge\ \tfrac14+\theta(1-q_v)\qquad\text{for every }\theta\in[\tfrac14,\tfrac12].
\]
The function $C$ is increasing, and $s_v\in[\frac15,\frac45]$. Since $\frac14C(\frac45)=0.5029\ldots$ and $\frac12C(\frac15)=0.5578\ldots$, the number $\theta=0.53/C(s_v)$ is allowed for every $v$, and
\[
\mathcal G\ \ge\ \tfrac14\sum_vx_vC(s_v)+0.53\Bigl(n-\sum_vx_vq_v\Bigr).
\]
The first sum is $-\sum_i\log(p_i(1-p_i))=n\log4+\mathcal A$. In the second sum, collect the terms by the label $u$ in conflict with $v$: $\sum_vx_vq_v=\sum_u\frac{x_u}{s_u}\sum_{v}x_v$, where the inner sum over the labels $v$ in conflict with $u$ is at most $\frac12$. The sum of $x_u/s_u$ is $1$ for each of the $2n$ colour classes. So $\sum_vx_vq_v\le n$, and
\[
\mathcal G-\mathcal A\ \ge\ \tfrac14\bigl(n\log4-3\mathcal A\bigr)\ \ge\ \tfrac n4\bigl(\log4-3\log\tfrac{25}{16}\bigr)\ >\ 0.0118\,n ,
\]
because $4p_i(1-p_i)\ge\frac{16}{25}$. This gives $2^nP\ge e^{\E L}\ge e^{0.0059\,n}$.

\emph{The factor $2$.} The function $f$ in (7.1) is convex for $L\le(n-1)\log2$ and concave after that. We claim that on $L\le n\log2$ it lies above its tangent at $0$. This is clear on the convex part. On the concave part it is enough to check the end $L=n\log2$, where $f=2^{n-1}$, while the tangent is less than $1+n\log2$. The tangent has the value $1-2^{-n-1}$ and the slope $1-2^{-n}$ at $0$. So $2^{n-1}P\ge1$ if $\E L\,(1-2^{-n})\ge2^{-n-1}$, that is, if $\mathcal G-\mathcal A\ge1/(2^n-1)$. This holds for $n\ge8$, since $0.0118\cdot8>\frac1{255}$.\pmark

The value $\frac15$ is close to the limit of this proof: it needs $4p_i(1-p_i)>4^{-1/3}$, or $p_i>0.196$.

\stitle{8}{Two groups of rows}

\wthm{8.1}Let the rows of $G$ be divided into two groups $I$ and $T$, with conflicts only between a row of $I$ and a row of $T$, and let every label have exactly $d$ neighbours. For $i\in I$ and $j\in T$ let $D_{ij}$ be the largest number of neighbours that a label of row $i$ has in row $j$. If
\[
\sum_{j\in T}D_{ij}\le2d\ \text{ for all }i\in I\qquad\text{and}\qquad\sum_{i\in I}D_{ij}\le2d\ \text{ for all }j\in T,
\]
then $\IT(G)\ge2d^n$.\upr

Nothing is assumed about the numbers of neighbours that labels of $T$ have in single rows. For example, the hypothesis holds if every row is linked to at most $r$ others and no label of $I$ has more than $2d/r$ neighbours in a single row. For even $n$ the ring satisfies the hypothesis, with $r=2$.

\lead{Step 1: a random matrix.} Counting the edges from both sides gives $|I|=|T|=k$. We use masses $1/d$. For a label $y$ of row $i\in I$ let $q_{ij}(y)$ be the mass of its neighbours in row $j\in T$, so $\sum_jq_{ij}(y)=1$. Choose the labels $y_i$, $i\in I$, uniformly and independently. The means $\E q_{ij}(y_i)$ have row sums $1$. They also have column sums $1$, because the conflict mass at row $j$ is $2$.

The matrix $(D_{ij}/d)$ has row and column sums at most $2$. Add nonnegative numbers to get a matrix $\beta$ with all row and column sums equal to $2$; if $a_i$ and $b_j$ are the missing amounts, with the total $c>0$, add $a_ib_j/c$. Put $U_{ij}=\beta_{ij}-q_{ij}(y_i)$. Then
\entry{(i)}{$U$ is nonnegative with row sums $1$, and its rows are independent;}
\entry{(ii)}{$\E U$ is doubly stochastic;}
\entry{(iii)}{all column sums $s_j=\sum_iU_{ij}$ are at most $2$, and $\sum_j\max U_{ij}\le2$ for every row $i$.}

The labels of row $j$ without a conflict have mass at least $2-\sum_iq_{ij}(y_i)=s_j$. So $Z\ge2^k\,\E\prod_js_j$, and the theorem follows from the next statement, which concerns matrices only.

\stmt[clay]{PROPOSITION 8.2}A random $k\times k$ matrix with finitely many values and the properties (i), (ii), (iii) satisfies $\E\prod_js_j\ge2^{1-k}$.\upr

\lead{Step 2: from column sums to a permanent.} Let $\lambda=\frac7{15}$.

\stmt{LEMMA 8.3}Let $U$ be a nonnegative $k\times k$ matrix with row sums $1$ and column sums $s_j\le2$. Then
\[
\prod_js_j\ \ge\ \per\bigl(U_{ij}\,e^{\lambda(1-U_{ij})}\bigr).
\]\upr

\pf Expand $\prod_js_j=\sum_g\prod_jU_{g(j)j}$ over all functions $g$ from columns to rows. Starting with such a $g$, repeat the following as long as some row is not a value of $g$: take the first such row $i$, choose a column $j$ with probability $U_{ij}$, and put $g(j)=i$. If the process ends, it ends with a permutation. For every $g$ the probabilities of the different final permutations have sum at most $1$. So $\prod_js_j$ is at least the sum over all permutations $\pi$ of $\sum_g\prod_jU_{g(j)j}\Pr(g\to\pi)$.

Fix $\pi$ and number the rows so that $\pi$ is the identity. Let $F$ be a set of arcs $j\to i$, $i\ne j$, with at most one arc from every $j$ and without directed cycles. It gives a function $g$: put $g(j)=i$ if $j\to i$ is in $F$, and $g(j)=j$ if there is no arc from $j$. A row $i$ is not a value of $g$ exactly if an arc starts, but no arc ends at $i$. If the process then chooses the column $i$, which has probability $U_{ii}$, the arc from $i$ disappears. As long as there are arcs there is such a row $i$, since there are no cycles. So from $g$ the process can reach the identity with probability at least $\prod U_{jj}$ over all $j$ from which an arc starts. Different $F$ give different $g$. With $w_{ji}=U_{ij}$ for $i\ne j$, the contribution of $\pi$ is at least
\[
\prod_iU_{ii}\cdot\Phi,\qquad\Phi=\sum_F\prod_{j\to i\text{ in }F}w_{ji} .
\]
It remains to show $\Phi\ge\exp\bigl(\lambda\sum_i(1-U_{ii})\bigr)$. Let $a_j=\sum_iw_{ji}=s_j-U_{jj}\in[0,2]$. We have $\sum_jw_{ji}=1-U_{ii}\le1$, and $\sum_ja_j=\sum_i(1-U_{ii})$.

For every $j$ with $a_j>0$ choose a head $j^+$, equal to $i$ with probability $w_{ji}/a_j$, and keep the arc $j\to j^+$ with probability $\theta_j=a_j/(1+a_j)$, all independently. Then $\Phi=\prod_j(1+a_j)$ times the probability that the kept arcs contain no cycle. Given all heads, the possible cycles $J$ are disjoint and have at least two elements, and this probability is $\prod_J(1-\prod_{j\in J}\theta_j)$. For every $j\in J$ we have $\prod_J\theta\le\theta_j\theta_{j^+}$, and $J$ has at least two elements, so
\[
-\log\Bigl(1-\prod_{j\in J}\theta_j\Bigr)\ \le\ \tfrac12\sum_{j\in J}-\log(1-\theta_j\theta_{j^+}).
\]
We extend the sum on the right to all $j$, whether on a cycle or not. By Jensen's inequality, and as $1-\theta_j\theta_i=\frac{1+a_j+a_i}{(1+a_j)(1+a_i)}$,
\[
\log\Phi\ \ge\ \sum_j\log(1+a_j)-\sum_{j,i}w_{ji}H(a_j,a_i),
\]
where
\[
H(a,b)=\frac1{2a}\log\frac{(1+a)(1+b)}{1+a+b}=\frac12\int_{1/(1+b)}^1\!\frac{du}{1+au} .
\]
The integral is convex in $a$, so on $[0,2]$ it lies below the chord, $H(a,b)\le H(2,b)+(1-\frac a2)\bigl(H(0,b)-H(2,b)\bigr)$. The difference $H(0,b)-H(2,b)$ is the integral of $\frac u{1+2u}$, so it increases with $b$, and at $b=2$ it is $\frac13-\frac14\log\frac95<\frac15$. Hence
\[
H(a,b)\ \le\ \frac{2-a}{10}+V(b),\qquad V(b)=H(2,b)=\frac14\log\frac{3(1+b)}{3+b}\ge0 .
\]
Insert this, and use $\sum_iw_{ji}=a_j$ and $\sum_jw_{ji}\le1$:
\[
\log\Phi\ \ge\ \sum_j\Bigl(\log(1+a_j)-\frac{a_j(2-a_j)}{10}-V(a_j)\Bigr)=\sum_j\bigl(\lambda a_j+\Delta(a_j)\bigr),
\]
where $\Delta(a)=\frac34\log(1+a)+\frac14\log(1+\frac a3)-\frac23a+\frac{a^2}{10}$. We show $\Delta\ge0$ on $[0,2]$. The second derivative $\Delta''(a)=\frac15-\frac3{4(1+a)^2}-\frac1{4(3+a)^2}$ is increasing and positive at $\frac32$. Further $\Delta(0)=0$, $\Delta'(0)=\frac16$, $\Delta'(\frac32)=-\frac1{90}$ and $\Delta(\frac32)>\frac1{100}$. On $[0,\frac32]$ the derivative is convex, positive at the left end and negative at the right end, so it changes its sign once, and $\Delta$ is at least the smaller of its values at the ends. On $[\frac32,2]$ the function is convex and lies above its tangent at $\frac32$, which is at least $\frac1{100}-\frac1{180}>0$.\pmark

\lead{Step 3: one row.} For a probability vector $b$ let $R(b)=-\sum_j(1-b_j)\log(1-b_j)$, with $0\log0=0$.

\stmt{LEMMA 8.4}Let $u$ be a random probability vector with finitely many values, $b=\E u$, and $\sum_j\max u_j\le2$. Then
\[
\lambda\,\E\Bigl(1-\sum_ju_j^2\Bigr)\ \ge\ R(b)-\log2 .
\]\upr

\pf Let $\beta_j=\max u_j$, so $b_j\le\beta_j\le1$ and $\E\sum u_j^2\le\sum b_j\beta_j$. Let $x\ge y$ be the two largest entries of $b$ (add a zero if there is only one), $t=1-x-y$, $g=x-y$, and let $Q$ be the sum of the squares of the other entries. The sum $\sum b_j\beta_j$ under the conditions $b_j\le\beta_j\le1$, $\sum\beta_j\le2$ is largest if, starting with $\beta=b$, one first raises the largest entry to $1$ and then the second one by the rest, $x$. This gives
\[
\E\sum u_j^2\ \le\ x+y(x+y)+Q=x+y(1-t)+Q,\qquad\E\Bigl(1-\sum u_j^2\Bigr)\ \ge\ t(1+y)-Q .
\]
Write $\rho(z)=-(1-z)\log(1-z)$. Then $\rho(z)\le z-\frac12z^2$, so the other entries contribute at most $t-\frac12Q$ to $R(b)$. For the first two put $u=\frac{1-x}{1+t}$, so $1-u=\frac{1-y}{1+t}$. The entropy bound $-u\log u-(1-u)\log(1-u)\le\log2-2(u-\frac12)^2$ gives
\[
\rho(x)+\rho(y)\ \le\ (1+t)\log\frac2{1+t}-\frac{g^2}{2(1+t)} .
\]
Since $y=\frac12(1-t-g)$, it follows that $R(b)-\log2-\lambda\bigl(t(1+y)-Q\bigr)$ is at most
\[
\begin{aligned}[t]&\bigl(\log2-\tfrac32\lambda\bigr)t-\bigl[(1+t)\log(1+t)-t\bigr]+\tfrac12\lambda t^2\\&\qquad+\tfrac12\lambda tg-\frac{g^2}{2(1+t)}+\bigl(\lambda-\tfrac12\bigr)Q .\end{aligned}
\]
Here $\frac32\lambda=0.7>\log2$ and $\lambda<\frac12$. From $\log(1+t)\ge\frac{2t}{2+t}$ the bracket is at least $\frac{t^2}{2+t}\ge\frac{t^2}3$. The two terms with $g$ are at most $\frac18\lambda^2t^2(1+t)\le\frac14\lambda^2t^2$. As $\frac12\lambda+\frac14\lambda^2<0.29<\frac13$, the expression is not positive.\pmark

\lead{Step 4: the end.} Let $b_{ij}=\E U_{ij}$ and $a_{ij}=\E\bigl[U_{ij}e^{\lambda(1-U_{ij})}\bigr]$. A permanent takes one entry from each row, and the rows of $U$ are independent. So Lemma~8.3 gives $\E\prod_js_j\ge\per(a_{ij})$. The matrix $(b_{ij})$ is doubly stochastic. By Theorem~4.8 of \cite{CP}, a permanent bound of the kind of Schrijver and Gurvits \cite{Sch,Gu} that is verified in Lean, for every row $r$
\[
\log\per(a_{ij})\ \ge\ \sum_{i,j}b_{ij}\log\frac{a_{ij}}{b_{ij}}-\sum_{i\ne r}R(b_i),
\]
where $b_i$ is row $i$ and terms with $b_{ij}=0$ are left out. By Jensen's inequality for the probability law with density $U_{ij}/b_{ij}$, we have $b_{ij}\log(a_{ij}/b_{ij})\ge\lambda\,\E\,U_{ij}(1-U_{ij})$. The sum over $j$ is at least $\lambda\,\E(1-\sum_jU_{ij}^2)$. This is not negative for $i=r$, and for $i\ne r$ it is at least $R(b_i)-\log2$ by Lemma~8.4. So $\log\per(a_{ij})\ge-(k-1)\log2$. This proves Proposition~8.2 and Theorem~8.1.\pmark

\stitle{9}{Perfect conflict graphs}

Let $K$ be the graph on all labels in which two labels are adjacent if they are in conflict or lie in the same row. An independent transversal is an independent set of $n$ vertices of~$K$. A graph is \emph{perfect} if in every induced subgraph the chromatic number is the size of the largest clique. Let $E$ be the number of conflicts, let $d_j(v)$ be the number of neighbours of a label $v$ in another row~$j$, and
\[
S=\frac1{d^3}\sum_v\sum_{j}d_j(v)\,\bigl(d-d_j(v)\bigr)\ \ge\ 0,
\]
where $j$ runs over the rows other than that of~$v$.

\thm{9.1}{perfect_graph, perfect, perfect_few_conflicts, perfect_spread}If $K$ is perfect, then
\[
\IT(G)\ \ge\ (2d)^n\,2^{-E/d^2+S/6}\ \ge\ d^n .
\]
So $\IT(G)\ge2d^n$ if $E\le(n-1)d^2$, or if $S\ge6$, or if every label has at most $\frac d2$ neighbours in any one other row.\upr

The same holds for a graph with masses, with $Z\ge2^{n-e+S/6}$ (\lean{perfect_masses}), where $e$ is the conflict mass, $\ell_j(v)$ is the mass of the neighbours of $v$ in row~$j$ and $S=\sum_vm_v\sum_j\ell_j(v)(1-\ell_j(v))$. For the ring $K$ is perfect, $e=n$ and $S=0$, so there the theorem gives only half of the true number. If the graph of rows is not connected, one can treat each component by itself. It is enough that one of them satisfies one of the conditions, or has at most seven rows (Lemma~2.1), since the others have $Z\ge1$.

\lead{Which graphs are covered?} \emph{Gluing.} If two systems have one row in common and there are no conflicts between their other rows, then the union has a perfect $K$ if both parts do. For the row is a clique that separates $K$, and gluing perfect graphs along a clique gives a perfect graph. For two rows $K$ is the complement of a bipartite graph, so it is perfect. Hence $K$ is perfect if the graph of rows is a forest.

\stmt{LEMMA 9.2}If any two neighbours of a label that lie in different rows are adjacent, then $K$ is perfect. This contains the case that every label has neighbours in at most one other row.\upr

\pf By the strong perfect graph theorem \cite{CRST} we have to exclude induced odd cycles of length $k\ge5$ and their complements for $k\ge7$. Call an edge of $K$ a \emph{row edge} or a \emph{conflict}. By the hypothesis two non-adjacent neighbours of $v$ in $K$ are joined to $v$ by edges of different kinds, since a row is a clique and the neighbours of $v$ in $G$ form a clique of~$K$. In an induced cycle the kinds therefore alternate, and $k$ is even. In the complement of a cycle on $\mathbb Z/k$ the vertices $i$ and $j$ are adjacent unless $j=i$ or $j=i\pm1$. The neighbours $i+2,i+3,\dots,i+k-2$ of $i$ are joined to $i$ by edges of alternating kinds, as consecutive ones are not adjacent. Their number $k-3$ is even, so $\{i,i+2\}$ and $\{i,i-2\}$ are of different kinds. The $k$ edges $\{i,i+2\}$ form one cycle, as $k$ is odd, and their kinds alternate along it. This is impossible.\pmark

For forests of rows and for the graphs of Lemma~9.2 the bound $2d^n$ is known (Table~1.1). For graphs glued from such parts, in which a label has neighbours in several parts, we found no earlier proof.

\lead{Example.} Take $t\ge2$ \emph{blocks} of four rows and $t+1$ \emph{common rows}, one before, between and after the blocks, so $n=5t+1$; let $d\ge4$ be even. Divide every row of a block into four groups of $\frac d2$ labels. For any three rows of a block take one group from each and join them completely; this uses three groups of every row. The fourth groups of the first two rows are completely joined to one half each of the common row before the block, those of the other two rows to one half each of the common row after it. The two divisions of an inner common row into halves cross each other in four sets of $\frac d2$ labels. By Lemma~9.2 and gluing $K$ is perfect. Only the labels of the two outer common rows have degree $\frac d2$, all others have degree~$d$. So $E=(n-1)d^2$, the largest value allowed in Theorem~9.1. As $S=4t$, the theorem gives $\IT(G)\ge2^{1+2t/3}d^n$. The hypotheses of the other lines of Table~1.1 are not satisfied, except those of Theorem~10.4, whose proof uses Theorem~9.1. For instance, all sums in Theorem~3.1 are at least $2$, no link is dense in the sense of \cite[Section~5]{CP}, two neighbours of a label of an inner common row need not be adjacent, and if one deletes the two outer common rows, every row that is left has at least three partners.

The example shows only that Theorem~9.1 is not contained in the rest of the table. This graph has a short direct proof with a better bound. Whatever the labels in the common rows are, a block can be completed in $38\,(\frac d2)^4$ ways, so $\IT(G)=2\,(4.75)^t\,d^n$. We do not know a graph for which the bound $2d^n$ follows from Theorem~9.1 but not from the rest of the table or a direct argument.

\lead{Limits.} $K$ is not perfect in general if the rows form a cycle: one label in each of five rows can give an induced $5$-cycle. It is also not perfect for all bipartite $G$: take $u,u'$ in one row, $v,w,x$ in three others and the conflicts $uv,vw,wx,xu'$.

\lead{Chordal graphs.} If $K$ is chordal, the bound $2d^n$ needs no entropy: if $n\ge2$, there is a row in which at most $d$ labels have conflicts, and such rows can be removed one after another \cite[Theorem~8.8]{CP}. To find the row, represent the labels by subtrees of a tree, such that two labels are adjacent in $K$ exactly if their subtrees meet. The subtrees of a row~$i$ have a common node~$t_i$. We have $t_i\ne t_j$ for $i\ne j$, since otherwise a label of row $j$ would have $2d$ neighbours in row~$i$. Choose the representation such that the smallest subtree $R$ containing all $t_i$ has as few nodes as possible. Let $t_i$ be a leaf of~$R$, and let $q$ be the first node after $t_i$ in $R$ that is some $t_j$ or a branching node of~$R$. If a label $v$ of row $i$ is in conflict with a label $u$, then $q$ lies in $v$ or in~$u$, because $q$ separates $t_i$ from all other~$t_j$.

Suppose that some label outside row $i$ contains $q$. Among these labels let $u^*$ be one that contains the longest part of the path from $q$ to~$t_i$. Every label $v$ of row $i$ that has a conflict is in conflict with~$u^*$. This is clear if $v$ contains~$q$. Otherwise $v$ is in conflict with a label $u$ that contains~$q$. Then $u$, $v$ and the path meet pairwise, so they have a common node, and it also lies in~$u^*$. So at most $d$ labels of row $i$ have conflicts. Now suppose that no label outside row $i$ contains~$q$. Then no such label meets the path from $t_i$ to $q$. So we can add this path to all labels of row $i$ without a new conflict, and take $q$ as the new~$t_i$. If $q$ is some $t_j$, this is impossible, as shown above; if $q$ is a branching node, $R$ becomes smaller, against the choice.

\lead{Entropy.} We prove the theorem for masses, but divide all masses by two. So $x_v>0$ are numbers with sum $1$ in every row, and the neighbours of a label have weight at most $\frac12$. Let $P$ be the convex hull of the indicator vectors of the independent transversals. For $p\in P$ let $H(p)$ be the largest entropy of a random independent transversal that contains each $v$ with probability $p_v$, let $F(p)=-\sum_vp_v\log p_v$, and
\[
\Lambda(p)=\sum_{m\ge2}\frac1{m(m-1)}\sum_{(v_1,\dots,v_m)}p_{v_1}\cdots p_{v_m},
\]
where the inner sum is over all $m$-tuples, with repetitions allowed, whose entries form a clique of $K$ that meets at least two rows.

\stmt{PROPOSITION 9.3}If $K$ is perfect, then $F(p)-H(p)\le\Lambda(p)$ for all $p\in P$.\upr

If $K$ is the line graph of a bipartite graph, then $F-\Lambda$ is the Bethe entropy, and the proposition is the inequality of Schrijver \cite{Sch} and Gurvits \cite{Gu} for permanents.

\pf Write $h(t)=-t\log t$ and $p(A)=\sum_{v\in A}p_v$. For a clique $A$ let $\mathcal E(A)=\sum_{v\in A}h(p_v)+h(1-p(A))$, and $\mathcal E(\emptyset)=0$. Let $\Delta(A)=\sum_{B\subseteq A}(-1)^{|A\setminus B|}\mathcal E(B)$. The sum of $\Delta(A)$ over all nonempty subsets of a row is $\mathcal E$ of the row, which is the entropy of~$p$ there. For $|A|\ge2$ the terms $h(p_v)$ cancel in $\Delta(A)$, and $h(1-t)=t-\sum_{m\ge2}t^m/(m(m-1))$ leaves the tuples with the set of entries~$A$. So
\begin{equation}\tag{9.1}
F-\Lambda=\sum_A\Delta(A),
\end{equation}
summed over all nonempty cliques. All series converge uniformly, since $p(A)\le1$ on~$P$.

\emph{Second derivatives.} Fix $p\in P$ that is not a vertex. Omit the labels with $p_v=0$; let $s$ be the number of the others. Let $Q$ be the smallest face of $P$ that contains $p$, $f\ge1$ its dimension, and $C$ the covariance matrix of the law with the largest entropy. This law gives positive probability to every vertex of~$Q$, so the image of $C$ is the space of directions of~$Q$. On this space the second derivative of $H$ is $-C^{-1}$, hence $\operatorname{tr}(C\,\nabla^2H)=-f$. Let $X_A\in\{0,1\}$ be the number of chosen labels in the clique~$A$. If $p(A)<1$, then
\[
\operatorname{tr}\bigl(C\,\nabla^2\mathcal E(A)\bigr)=-\sum_{v\in A}\frac{p_v(1-p_v)}{p_v}-\frac{\operatorname{Var}X_A}{1-p(A)}=-|A|.
\]
If $p(A)=1$, then $p(A)=1$ on all of~$Q$, the last term is missing, and the trace is $-|A|+1$. A clique with $p(A)=1$ is contained in no larger one, and its proper subsets have $p<1$. So in the sum (9.1) each such clique contributes $+1$ exactly once, and the terms $-|A|$ give $-s$. Let $\kappa$ be the number of cliques with $p(A)=1$ that meet at least two rows. The $n$ rows also have $p=1$. Hence $\operatorname{tr}(C\,\nabla^2(F-\Lambda))=-s+n+\kappa$.

\emph{Perfectness.} The independent sets of a perfect graph have as convex hull the set of all $p\ge0$ with $p(A)\le1$ for all cliques $A$ (Chv\'atal \cite{Ch}). So $P$ is the part of this set where every row has $p=1$. Thus $Q$ is given, among the $s$ labels, by $n+\kappa$ equations, and $f\ge s-n-\kappa$. With $D=F-H$ we get
\[
\operatorname{tr}\bigl(C\,\nabla^2(D-\Lambda)\bigr)=-s+n+\kappa+f\ \ge\ 0 .
\]
\emph{Maximum.} Suppose that $D-\Lambda$ is positive somewhere. For small $\varepsilon>0$ the function $D-\Lambda+\varepsilon\sum p_v^2$, which is continuous on~$P$ (for $H$, a concave function on a polytope, this follows from compactness), has a maximum larger than $\varepsilon n$. At the vertices $D=\Lambda=0$ and its value is $\varepsilon n$. So the maximum is at some $p$ that is not a vertex, and there the second derivative along $Q$ is at most~$0$ in every direction. But its trace with $C$ is at least $2\varepsilon\operatorname{tr}C>0$, a contradiction.\pmark

\lead{Proof of Theorem 9.1.} \emph{The point $x$ lies in $P$.} Let $A$ be a clique that meets the rows $i$ and $j$. The part of $A$ outside row $i$ consists of neighbours of a label in row~$i$, so it has weight at most $\frac12$. The same holds for $j$. Together these parts contain~$A$, so $x(A)\le1$.

Let $\mu$ be a law on the independent transversals with these marginals and entropy $H(x)$. The probability $\PP$ that independent random labels of the rows have no conflict is $\sum_T\prod_{v\in T}x_v$. By Jensen's inequality for the logarithm, $\log\PP\ge H(x)+\sum_vx_v\log x_v=-D(x)\ge-\Lambda(x)$. As $Z=2^n\PP$, it remains to show
\begin{equation}\tag{9.2}
\Lambda(x)\ \le\ \bigl(e-\tfrac16S\bigr)\log2 .
\end{equation}
For $0\le a,b\le\frac12$ let
\[
k(a,b)=\int_0^1\!\!\int_0^1\frac{ds\,dt}{1-sa-tb}=\sum_{m\ge2}\sum_{h=1}^{m-1}\binom mh\frac{a^{h-1}b^{m-h-1}}{m(m-1)} .
\]
Let $r_v\le\frac12$ be the weight of all neighbours of $v$, and $r_{v,j}$ that of its neighbours in row~$j$. Put $B=\sum x_ux_v\,k(r_u,r_v)$, summed over all conflicts $uv$, and let $B_2$ be the same sum with $k(r_{u,j},r_{v,i})$ for $u$ in row $i$ and $v$ in row~$j$. Expand $B$ by the series. A term belongs to a tuple whose positions are divided into two groups: one contains $v$ in its first position and otherwise neighbours of~$u$, the other $u$ in its first position and otherwise neighbours of~$v$. Take a tuple that occurs in $\Lambda$ and meets $c$ rows. For each of the $2^{c-1}-1$ divisions of these rows into two nonempty parts it occurs in this way, with the same factor. So $B\ge\Lambda_2+3(\Lambda-\Lambda_2)$, where $\Lambda_2$ is the part of $\Lambda$ from the tuples that meet exactly two rows. In the same way $B_2\ge\Lambda_2$. Hence
\[
\Lambda\ \le\ \tfrac13(B+2\Lambda_2)\ \le\ \tfrac13(B+2B_2).
\]
The function $k$ increases in both variables, and $k(\frac12,\frac12)=4\log2$. The sum of $x_ux_v$ over all conflicts is $\frac e4$. So $B\le e\log2$. The function $k(a,\frac12)$ is convex in $a$, with $k(0,\frac12)=2\log2$. So $k(a,b)\le2(1+2a)\log2$, and the same with~$b$. Take the mean of the two bounds. In masses, $2r_{u,j}=\ell_j(u)$, and we get
\[
B_2\ \le\ \Bigl(e-\tfrac14\sum_{uv}m_um_v\bigl[(1-\ell_j(u))+(1-\ell_i(v))\bigr]\Bigr)\log2=\bigl(e-\tfrac14S\bigr)\log2 .
\]
This proves (9.2). As $e\le n$ and $S\ge0$, the first two conditions for $Z\ge2$ follow. If all $\ell_j(v)\le\frac12$, then $S\ge\frac12\sum_vm_v\sum_j\ell_j(v)=e$, so $n-e+\frac16S\ge n-\frac56e\ge\frac n6$, which is at least $1$ for $n\ge6$. For $n\le5$ use Lemma~2.1.\pmark

\lead{What is missing.} We do not know whether $\IT(G)\ge2d^n$ whenever $K$ is perfect. By the theorem a counterexample has $6(n-e)+S<6$, whatever $n$ is. So all but a bounded mass of its conflicts would be as in a union of rings and full pairs, where each label has all its neighbours in one row; we state this only as a guide. By Lemma~2.1 every component would have at least eight rows.

\stitle{10}{One row at a time}

In this section the loads of a system are bounded only where we say so. Fix a row $r$ of a system. For a label $v$ of $r$ let $Z_v$ be the sum over all choices of one label from every other row, of the product of the masses of these labels and of the factors $1-t$ over all pairs among them and~$v$. So $Z=\sum_vm_vZ_v$, and for a graph $Z_v=N_v/d^{\,n-1}$, where $N_v$ is the number of independent transversals that contain~$v$. A single $Z_v$ can be smaller than~$1$ \cite[Theorem~10.1]{CP}. We ask for less, namely that the geometric mean is at least~$1$:
\begin{equation}\tag{10.1}
\prod_{v\in r}Z_v^{\,m_v/2}\ \ge\ 1 .
\end{equation}
The arithmetic mean $\sum_v\frac{m_v}2Z_v=\frac12Z$ is no smaller, so (10.1) for one row gives $Z\ge2$. For a graph (10.1) says that $\prod_{v\in r}N_v\ge d^{\,2d(n-1)}$. In the ring all $Z_v$ are~$1$.

\lead{Question.} Does (10.1) hold for every row of every system in which all loads are at most~$1$? This would prove the conjecture. We know it for at most four rows, for the rows $r$ in Theorem~4.4 and for the classes below. Heuristic searches in floating point, with up to seven rows in general and up to $50$ rows in special families, found no exception.

\subsection*{10.1\quad One row and small groups}

\wthm{10.1}Let the rows other than $r$ be divided into groups, with no conflicts between different groups. Each group has at most three rows, or its graph of rows is a forest. Let the labels outside $r$ have load at most~$1$, and let every label of $r$ have load at most~$1$ from each single group. Then \textup{(10.1)} holds for~$r$, and $Z\ge2$.\upr

So for a graph $\IT(G)\ge2d^n$, although a label of $r$ may have $d$ neighbours in \emph{every} group. If the labels of $r$ have at most $d$ neighbours altogether, this bound is contained in Theorem~6.2 of \cite{CP}; there one may also contract links first. With one group the theorem gives (10.1) for all rows of all systems with at most four rows and loads at most~$1$. \emph{If all groups have at most two rows, the theorem is verified in Lean}; this includes (10.1) for at most three rows. The general case has a written proof, which uses two bounds from~\cite{CP} for rows from which some labels were deleted.

\pf \emph{Reduction.} First let the system be a graph with masses. Once $v$ is chosen, the groups are independent, so $Z_v$ is a product over the groups. The logarithms add up, and it is enough to treat a single group. A forest falls into trees, which we take as groups of their own. So the group has $k\le3$ rows, or it is a tree of at least three rows.

Let $s=s(v)\le1$ be the load of $v$, and $\sigma=\sum_v\frac{m_v}2s(v)$ its mean. Then $Z_v$ is the count for the group without the neighbours of~$v$, which have mass~$s$.

\emph{One row, or a tree of at least three rows.} Here $Z_v\ge2-s\ge1$, by Lemma~6.3(b) of~\cite{CP}.

\emph{Two or three rows.} Let $e$ be the conflict mass inside the group and $e_v\le e$ the part that is left without the neighbours of~$v$. The sum of the loads over the group, with the masses, is $2e+2\sigma\le2k$. Hence
\[
\chi_v:=k-s-e_v\ \ge\ \sigma-s .
\]
Let $k=2$, and let $a$ and $b$ be the masses deleted in the two rows, so $a+b=s$. Then $Z_v=(2-a)(2-b)-e_v=2-s+\chi_v+ab\ge2+\sigma-2s$. For $k=3$, Lemma~9.3 of \cite{CP} says $Z_v\ge(2-s)(1+\chi_v)$, so $Z_v\ge(2-s)(1+\sigma-s)$. If $\sigma=0$, then $s=0$ for all~$v$, and $Z_v\ge2$. If $\sigma>0$, both bounds are positive for $0\le s\le1$, and their logarithms are concave in~$s$. A concave function on $[0,1]$ lies above its chord, so the mean of $\log Z_v$ over the row is at least
\[
(1-\sigma)\log(2+\sigma)+\sigma\log\sigma\quad(k=2),\qquad (1-\sigma)\log(2+2\sigma)+\sigma\log\sigma\quad(k=3).
\]
Both functions vanish at $\sigma=1$, where their derivatives are $1-\log3$ and $1-\log4$, so negative. Their second derivatives are $\frac{4-\sigma}{\sigma(2+\sigma)^2}$ and $\frac{1-\sigma}{\sigma(1+\sigma)^2}$, so both are convex. Hence they decrease on $(0,1]$ and are at least~$0$.

\emph{Conflicts of any strength.} Take rational strengths, the copies $(x,i)$ and the random shifts from the proof of Lemma~2.1. For all shifts the result is a graph with masses that satisfies the hypotheses, since a copy of $x$ has the same load from every row as~$x$. The mean over the shifts of the count for a label $(v,i)$ is $Z_v$. As the logarithm is concave, $\log Z_v$ is at least the mean of the logarithm of that count. Now add up over the labels of~$r$. The general case follows by continuity.\pmark

\subsection*{10.2\quad Gluing copies along a row}

The next statement explains (10.1). It says where a factor $2$ can come from, in a proof that aims only at $\IT(G)\ge d^n$. The method is the \emph{tensor power trick}: take many copies, and a loss that grows slowly disappears in the limit. It is standard; Alon and Ruzsa used it for the number of copies of a tree in a graph, see \cite[Section~2]{CFS}. We only apply it here.

Give the labels of $r$ also weights $w_v>0$. Let $K^{(k)}$ consist of $k$ copies of a system $K$ that have the row $r$ in common, with no conflicts between different copies. It has $k(n-1)+1$ rows, not~$kn$.

\stmt[clay]{PROPOSITION 10.2}Let $K$ be a system with $n$ rows, and $r$ one of them. Suppose that there are numbers $\varepsilon_k\to0$, which do not depend on $w$, such that for all $k$ and all weights $w$ on~$r$
\begin{equation}\tag{10.2}
\sum_{v\in r}m_vw_vZ_v^{\,k}\ \ge\ e^{-\varepsilon_kk}\prod_{v\in r}w_v^{\,m_v/2} .
\end{equation}
Then \textup{(10.1)} holds. Conversely, \textup{(10.1)} gives \textup{(10.2)} with the factor $2$ in place of $e^{-\varepsilon_kk}$.\upr

The left side is the weighted count for $K^{(k)}$, because the copies are independent once $v$ is chosen. In a graph with $N=k(n-1)+1$ rows, (10.2) is a bound of the form $d^{N}$, up to a factor $e^{-o(N)}$, for the count with weights on one row. So for these glued graphs a bound of the order $d^N$ is as good as $2d^N$. But a label of $r$ can have load $1$ from \emph{each} copy. A method that needs the total load to be at most~$1$ cannot be used here.

\pf Let $\delta>0$ and $w_v=\max(Z_v,\delta)^{-k}$. The left side of (10.2) is at most $\sum m_v=2$. Take the power $-1/k$ and let $k\to\infty$: the product of the numbers $\max(Z_v,\delta)^{m_v/2}$ is at least~$1$. Now let $\delta\to0$. Conversely, the weighted arithmetic mean of the numbers $w_vZ_v^k$ is at least their geometric mean.\pmark

\subsection*{10.3\quad Weights on all rows, and blocks}

A \emph{block} of the graph of rows is a link that lies in no cycle, or a maximal set of at least three rows that stays connected if any one row is removed. Every link lies in exactly one block. Now give every label of every row a weight $w_v>0$, and let $Z(w)$ be the count with the masses $m_vw_v$. The row $i$ contributes the geometric mean $\gamma_i=\prod_vw_v^{m_v/2}$ of its weights. Consider the bound
\begin{equation}\tag{10.3}
Z(w)\ \ge\ 2\prod_i\gamma_i\qquad\text{for all weights }w>0 .
\end{equation}
It contains $Z\ge2$. It also contains (10.1) for every row: put $w_v=1/\max(Z_v,\delta)$ on this row, $w=1$ elsewhere, and let $\delta\to0$.

\stmt[clay]{PROPOSITION 10.3}Let two systems have exactly one row in common, with the same masses, and suppose that there are no conflicts between their other rows. If \textup{(10.3)} holds for both, then it holds for their union.\upr

\pf Let $r$ be the common row, and let $A_v$ and $B_v$ be the weighted counts over the other rows of the first and of the second system, for a label $v$ of~$r$. In the first system replace the weights on $r$ by $1/\max(A_v,\delta)$. The weighted count is then at most~$2$, so (10.3) gives $\prod_v\max(A_v,\delta)^{m_v/2}\ge\prod\gamma_i$, over the other rows $i$ of the first system. For $\delta\to0$ the same holds for~$A_v$, and also for $B_v$ with the rows of the second system. The count for the union is $\sum_vm_vw_vA_vB_v$. It is at least twice the geometric mean of the numbers $w_vA_vB_v$, and so at least $2\gamma_r$ times the product of the $\gamma_i$ over all other rows.\pmark

\wthm{10.4}Let every label have load at most $1$ from each single block of the graph of rows. Suppose that every block $B$, with $n_B$ rows, conflict mass $e_B$ and the number $S_B$ of Section~9, satisfies one of the following:
\entry{(a)}{it has two rows;}
\entry{(b)}{its graph $K$ of Section~9 is perfect, the conflicts have strengths $0$ and $1$, and $n_B-e_B+\frac16S_B\ge1$.}
Then \textup{(10.3)} holds. In particular $Z\ge2$, and \textup{(10.1)} holds for every row.\upr

\emph{If the graph of rows is a forest, only (a) occurs, and this case is verified in Lean.} There the bound $\IT(G)\ge2d^n$ itself is elementary, also if a label has $d$ neighbours in every other row: there are $2d$ choices at a root, and then at least $d$ in every further row, since only one earlier row blocks labels. science-prince notes this in \cite[\lean{PROGRESS.md}, Section~5]{SPa}. What the theorem adds are the weights. For (b), Lean has (10.3) for a single block: if $K$ is perfect, the conflicts have strengths $0$ and~$1$, and all loads are at most~$1$, then $Z(w)\ge2^{\,n-e+S/6}\prod\gamma_i$ (\lean{perfect_weights}). The gluing of such blocks by Proposition~10.3 is not in Lean, so (b) for several blocks is a written proof. In (b) we do not know an example that has no simpler proof of $2d^n$.

\pf For a row without conflicts (10.3) is the inequality of the means. If two systems have no row in common and no conflicts with each other, their counts and bounds multiply. So by Proposition~10.3, applied to one block after another, it is enough to prove (10.3) for each block.

\emph{Two rows.} Let $x_u=\frac12m_u$, and let $L$ be the largest value of $H(\pi)+\sum\pi_{uv}\log(1-t_{uv})$ for the laws $\pi$ of a pair of labels with the marginals~$x$. By Jensen's inequality, as in Section~9, $\log\frac{Z(w)}4\ge L+\sum x_u\log x_u+\sum x_u\log w_u$, where the sums are over the labels of both rows. The best $\pi$ has the form $x_ux_v(1-t_{uv})g_ug'_v$. Instead of it one takes $x_ux_v(1-t_{uv})(\alpha_u+\beta_v)$, where $\alpha$, $\beta$ solve the linear equations for the marginals, and finds that the loss of entropy is at most $\log2$. The details, with positivity and the limit case of loads equal to~$1$, are in the Lean proof (\lean{forest_masses}).

\emph{Perfect graphs.} We repeat the end of Section~9 with weights. Let $\mu$ be the law with marginals $x$ and entropy $H(x)$ on the independent transversals. Jensen's inequality gives
\[
\log\sum_T\prod_{v\in T}x_vw_v\ \ge\ H(x)+\sum_vx_v\log x_v+\sum_vx_v\log w_v\ \ge\ -\Lambda(x)+\sum_i\log\gamma_i .
\]
By (9.2), $\Lambda(x)\le(e_B-\frac16S_B)\log2$. Multiply by $2^{n_B}$.\pmark

\subsection*{10.4\quad Neighbours in different rows are adjacent}

The graphs of Lemma~9.2 satisfy \textup{(10.3)} without a condition on the conflict mass.

\thm{10.5}{components_weights}Let the system be a graph with masses in which any two neighbours of a label that lie in different rows are adjacent. If all loads are at most~$1$, then \textup{(10.3)} holds.\upr

For $w=1$ this is Theorem~8.5 of~\cite{CP}, and the first step below is taken from its proof. By Proposition~10.3, Theorem~10.4 remains true if some of its blocks are of this kind instead of (a) or~(b). The gluing is not in Lean. The proof uses the following bound for \emph{weighted matchings}.

\stmt{LEMMA 10.6}Let $k\ge1$ rows have probability vectors $(p_{ij})_j$ on a finite set of columns. Let every column sum $s_j=\sum_ip_{ij}$ be at most~$1$, and at most $\frac34$ if the column has more than two positive entries. Then there is a random choice of $k$ different columns, one for every row, such that row $i$ gets column $j$ with probability $p_{ij}$, and whose entropy is at least the sum of the entropies of the rows minus $(k-1)\log2$.\upr

Without the condition $s_j\le\frac34$ this is false: if $k=3$ and all nine $p_{ij}$ are $\frac13$, the entropy is at most $\log6$, which is less than $3\log3-2\log2$.

The proofs of the theorem and the lemma below are written with entropies. The proof in Lean has the same main steps, but works with weights. In place of the lemma it has the inequality that follows from it by Jensen's inequality (\lean{matchings}): for all weights $w_{ij}>0$ the sum of $\prod_iw_{i,j(i)}$ over all choices of different columns $j(i)$ is at least $2^{1-k}\prod_{i,j}(w_{ij}/p_{ij})^{p_{ij}}$. For the remaining case of the proof it has the corresponding form of Proposition~9.3 (\lean{capacity}).

\pf By Birkhoff's theorem there are such random choices, if one ignores the entropy. Let $I(p)$ be the sum of the entropies of the rows minus the largest entropy of such a choice. This is the least relative entropy with respect to the product of the rows. Relative entropy is jointly convex, so $I$ is convex in each single row. We show $I(p)\le(k-1)\log2$ by induction on~$k$; for $k=1$ we have $I=0$.

\emph{Full columns with two entries.} Let column $c$ have the two positive entries $u$ and $1-u$, in the rows $1$ and~$2$. Merge these rows into one with the entries $p_{1j}+p_{2j}$, $j\ne c$, and delete the column~$c$. The hypotheses remain true. If the merged row gets $j$ in a choice for the new system, give $j$ to row $1$ with probability $p_{1j}/(p_{1j}+p_{2j})$ and otherwise to row~$2$, and give $c$ to the other one. This has the right probabilities. The entropy of the choice and the entropy of the merged row both grow by the mean entropy of the split, and the entropies of the rows $1$ and $2$ contain in addition the entropy of $(u,1-u)$. So $I$ grows by at most $\log2$.

\emph{Moving mass.} Otherwise call a column \emph{open} if $s_j<1$ and it has at most two positive entries, or if $s_j<\frac34$. If a row has positive entries in two open columns, move mass from one to the other, in both directions, until an entry vanishes or a column is no longer open. As $I$ is convex in the row, it is at one of the two ends at least as large as before. There the number of positive entries is smaller, or it is the same and fewer columns are open. So after finitely many steps we can merge two rows as above, or every row has at most one positive entry in an open column, and no column with two entries is full.

\emph{The remaining case.} Two places $(i,j)$ are adjacent if they lie in one row or in one column. This is the line graph of a bipartite graph, so it is perfect, and Proposition~9.3 gives
\[
I(p)\ \le\ \sum_j\Bigl(c(s_j)-\sum_ic(p_{ij})\Bigr),\qquad c(t)=\sum_{m\ge2}\frac{t^m}{m(m-1)}=t+(1-t)\log(1-t).
\]
Let $g_j$ be $s_j\log2$ minus the term of column~$j$. As $\sum s_j=k$, we have to show $\sum g_j\ge\log2$. If column $j$ has one positive entry, $g_j=s_j\log2$. If it has $q$ of them, $\sum_ic(p_{ij})\ge q\,c(s_j/q)$ by convexity. For $q=2$ the bound $s\log2-c(s)+2c(\frac s2)$ is concave in $s$; it is $0$ for $s=0$ and $s=1$ and more than $\frac14$ for $s=\frac12$. So $g_j\ge0$, and $g_j\ge\frac12(1-s_j)$ if $s_j\ge\frac12$. For $q\ge3$ the quotient $(c(s)-q\,c(\frac sq))/s$ increases in $s\le\frac34$ and in~$q\le k$, so
\[
g_j\ \ge\ r_ks_j,\qquad r_k=\log2-\tfrac43\bigl(c(\tfrac34)-k\,c(\tfrac3{4k})\bigr).
\]
The numbers $r_k$ decrease, with $r_4>0.255$, $r_5>0.234$, $r_6>0.22$, $r_8>0.2$ and $r_k>0.155$ for all~$k$.

If a column with one entry has sum $1$, we are done. Otherwise all columns with one or two entries are open. Let $b$ be the number of columns with two entries. No row meets two of them, so $2b\le k$. Let $M$ and $P$ be the total mass of the columns with at least three entries and with one entry. Then $M+P\ge k-b$, and $\sum g_j\ge r_kM+P\log2$. For $k=2$ we have $M=0$ and $P\ge1$. For $k\ge9$ the sum is at least $5\cdot0.155$, for $k=7,8$ at least $4\cdot0.2$, and for $k=5$ at least $3\cdot0.234$. For $k=6$, $b\le2$ it is at least $4\cdot0.22$, and for $k\in\{3,4\}$, $b\le k-3$ at least $3\cdot0.255$. All these numbers are larger than~$\log2$.

There remain the pairs $(k,b)=(3,1),(4,2),(6,3)$. Here at most one row meets no column with two entries. So a column with at least three entries meets a row that already has an entry in an open column. Hence its sum is exactly $\frac34$, and $M$ is a multiple of~$\frac34$. For $k=6$ in the same way $P=0$, so $M>3$, that is, $M\ge\frac{15}4$, and $\frac{15}4\cdot0.22>\log2$. For $k=3,4$ let $\delta>0$ be $b$ minus the mass of the columns with two entries; then $M+P=2+\delta$. If $M\le\frac32$, then $0.255M+P\log2\ge0.255\cdot\frac32+\frac12\log2>\log2$. If $M\ge3$, then $0.255M>\log2$. If $M=\frac94$, then $\delta\ge\frac14$. Either all columns with two entries have sum at least $\frac12$, and they give $\sum g_j\ge\frac12\delta\ge\frac18$; or one of them has sum less than $\frac12$, so $\delta>\frac12$ and $P>\frac14$. Since $0.255\cdot\frac94+\frac18>\log2$, both are enough.\pmark

\lead{Proof of Theorem 10.5.} Put $x_v=\frac12m_v$. So every row has sum $1$ and every load is at most $\frac12$. We look for a random independent transversal that contains each $v$ with probability $x_v$, and whose entropy is at least the sum of the entropies of the rows minus $(n-1)\log2$. By Jensen's inequality, as in the proof of Theorem~10.4 for perfect graphs, this gives $Z(w)\ge2^n\cdot2^{-(n-1)}\prod\gamma_i$.

\emph{Components.} A component of $G$ that meets at least three rows is complete multipartite (\cite{CP}, proof of Theorem~8.5, Step~1). If it meets $q$ rows and has sum $s$, then for each of these rows the part outside it has sum at most $\frac12$. Adding up, $(q-1)s\le\frac q2$, so $s\le\frac34$. Call a component \emph{heavy} if it meets exactly two rows and has sum more than~$1$.

\emph{No heavy component.} Take the components as columns, and let $p_{ij}$ be the sum of the $x_v$ over the labels $v$ of row $i$ in component~$j$. Lemma~10.6 gives a choice of different components for the rows. In the chosen component each row takes a label independently, with probabilities proportional to~$x_v$. There is no conflict, and the difference of the entropies does not change.

\emph{A heavy component.} Let it have the labels $A$ in row $1$ and $B$ in row $2$, with sums $\alpha+\beta>1$. We claim that there is a random pair of labels $(x,y)$ of the two rows without a conflict, with the given probabilities $x_v$ for the single labels, such that always $x\in A$ or $y\in B$, and whose mutual information is at most $\log2$. Then we make the two rows into one, whose labels are these pairs, as far as they have positive probability. At most one label of a pair lies outside the component, and only it can have conflicts with other rows; the pair inherits them. So the loads do not grow, and neighbours in different rows are still adjacent. From a choice for the new system we get one for the old system, and the entropies of the two rows add up to that of the new row plus at most $\log2$. By induction on $n$ the theorem follows.

\emph{Proof of the claim.} Write $p$, $q$ for the probabilities in the two rows. We look for a density $h\ge0$ that is positive only for allowed pairs, with $\sum_yq_yh(x,y)=1=\sum_xp_xh(x,y)$ and $\sum p_xq_yh(x,y)^2\le2$. By Jensen's inequality the mutual information $\sum p_xq_yh\log h$ is then at most $\log2$.

First let $\alpha,\beta\ge\frac12$. Then each label is allowed with labels of sum at least $\frac12$ in the other row: for $x\in A$ this is the bound for the load, and for $x\notin A$ all of $B$ is allowed. Let $R(x,y)$ be $1$ for allowed pairs and $0$ otherwise, $\varrho_x=\sum_yq_yR(x,y)\ge\frac12$, and define $\varrho_y$ in the same way. For a function $f\ge0$ on row $2$ with $\sum q_yf_y=1$ let $f'_x=\bigl(1-\sum_yq_yR(x,y)f_y\bigr)/\varrho_x\ge0$. Then
\[
\sum_xp_xf'_x\ \le\ 2-2\sum_yq_yf_y\varrho_y\ \le\ 1 .
\]
So $f'$ plus a constant $a\ge0$ has mean $1$. Apply the same map to $f'+a$, from row $1$ to row~$2$. By Brouwer's theorem the composition has a fixed point~$f$; thus $f=(f'+a)'+a'$ with $a'\ge0$. Let $h=R\cdot(f'_x+f_y)$. By the definition of $f'$ we have $\sum_yq_yh=1$ for all~$x$, and by that of $f$ we have $\sum_xp_xh=1+(a'-a)\varrho_y$ for all~$y$. The total is $1$ in both cases, so $a=a'$. Finally $\sum p_xf'_x\varrho_x+\sum q_yf_y\varrho_y=\sum p_xq_yh=1$, hence $\sum p_xq_yh^2=\sum p_xf'_x+\sum q_yf_y\le2$.

Now let one of them, say $\alpha$, be less than $\frac12$, and put $u=1-\beta<\alpha$. For $x\in A$ let $\sigma_x$ be the sum of the labels of $B$ that are allowed with~$x$, so $\sigma_x\ge\beta-\frac12=\frac12-u>0$. Let
\[
h(x,y)=\begin{cases}1/\alpha&x\in A,\ y\notin B,\\ \tau_x=(1-\frac u\alpha)/\sigma_x&x\in A,\ y\in B,\text{ no conflict},\\ (1-\kappa_y)/(1-\alpha)&x\notin A,\ y\in B,\end{cases}
\]
and $0$ otherwise, where $\kappa_y$ is the sum of $p_x\tau_x$ over the $x\in A$ allowed with~$y$. We have $\kappa_y\le(\alpha-u)/(\frac12-u)\le1$, and $\sum_{y\in B}q_y\kappa_y=\alpha-u$. From this one reads off that all sums are~$1$. In $\sum p_xq_yh^2$ the third case contributes at most $1$, since there $h\le1/(1-\alpha)$, and the first two at most
\[
\frac u\alpha+\frac{(\alpha-u)^2}{\alpha(\frac12-u)}=1-\frac{(\alpha-u)(\frac12-\alpha)}{\alpha(\frac12-u)}\ \le\ 1 .
\]\pmark

\stitle{11}{Earlier work}

We compared the theorems with the literature by searches on the web on 23 and 24~December 2026, and with the public notes of science-prince on this conjecture. We did not use a citation index. The searches covered counts of independent transversals, list colourings and colourings with correspondences, entropy methods for bipartite graphs, and permanents.

\lead{General results.} Cames van Batenburg, Haxell, Kang and Wdowinski \cite{CHKW} prove the conjecture for $n\le3$ and a general bound with an exponent of about $n/2$. Tang and Zhao \cite{TZ} study the number for a fixed number of rows. Harris and Srinivasan \cite{HS}, Wanless and Wood \cite{WW} and others count when the rows are longer than $2d$. For bipartite graphs, the entropy method of Kahn, Galvin and Tetali and Zhao gives upper bounds for numbers of homomorphisms from regular bipartite graphs \cite{GT,Zh}; here we need lower bounds, and the conflicts are different for every pair of rows. For bipartite graphs with a partition, Cambie and Kang \cite{CaK} and Cambie, Haxell, Kang and Wdowinski \cite{CaH} treat the existence of independent transversals.

\lead{Section 3.} Choosing greedily in a random order is the argument behind the bound of Caro and Wei for independent sets, and random priorities are common for colourings. Fox, He and Manners \cite{FHM} average the logarithm of the product of the numbers of available colours over random orders, for an upper bound on the number of $k$-colourings. The largest number of neighbours of a label in one other row is the \emph{local degree} of Loh and Sudakov \cite{LS}; they, Glock and Sudakov \cite{GS} and Kang and Kelly \cite{KK} use it for the existence of independent transversals in rows of little more than $d$ labels, where it must be small compared with $d$. For Theorems~A and~3.1 the nearest result is the lower bound of Lin and Mudrock \cite[Theorem~1]{LM} for the number of DP-colourings of a multigraph, in terms of its numbers of vertices and edges and its degeneracy; it is the case of single rows in Theorem~A and contains a part of Theorem~3.1, see Section~3.2. It uses one order of the vertices, not a random one. So do Crane, Feghali, Lucke, Sullivan and Warr \cite{CFL}, who count list colourings with $\Delta$ colours, $\Delta$ the maximum degree, along one degeneracy order. They count the vertices with few earlier neighbours. From the same data, the numbers of vertices and edges and the largest number of earlier neighbours, \cite{LM} takes the worst case of the product, which is at least as good. For regular graphs they need a further step, for example two neighbours of the last vertex get the same colour; it has no counterpart here. We found no earlier count with a random order inside the layers of a degeneracy order, but we made only a few searches for it. Sun, Wang and Zeng \cite{SWZ} use random orders as in \cite{FHM}, again for upper bounds on numbers of colourings. We found no earlier count for rows with some labels without conflicts as in Theorem~3.3, and no earlier version of Theorem~3.2 other than the criterion in \cite[Theorem~8.8]{CP}.

\lead{Section 4.} The two steps for a single row are due to science-prince \cite[\lean{PROGRESS.md}, Sections 2 and 3]{SPa}. A row with one partner contributes at least half its mass. A row with exactly two partners and at most $d^2$ conflicts to each can be deleted if the pair of its partners gets additional conflicts of strength $(a_x+b_y-1)_+$, in our units; this does not raise the count. Repeating these steps and using Lemma~2.1 one gets Theorem~4.1 without rows of kind (a), so this part is theirs, up to the theorem on seven rows. The mixture with nested rows is the reason for the averaging: it keeps nested halves nested. The further deletions of science-prince are listed at the end of Section~4. Theorem~4.3 uses only the averaging of \cite[Theorem~8.4]{CP}; we found neither it nor Theorem~4.4 elsewhere.

\lead{Section 5.} science-prince used labels with the same neighbours for two groups of three rows (\cite[\lean{twin-blowdown}]{SPe}; the comparison is in \cite[Section~5]{CP}). The splitting of labels is a form of Lemma~5.5 of \cite{CP}, with a count that is sharp enough for seven rows outside.

\lead{Section 6.} For $m\ge k+1$ the nearest results are again those of science-prince \cite{SPa}. For two rows joined by $t\ge2$ paths of length $2$, and possibly by a link of conflict mass $M$, they prove $\IT(G)\ge2^{t-2}(2+2M)\,d^n$ (\lean{BOOKS.md}). Without the link this is $2^{t-1}d^n$, twice the bound $2^{t-2}d^n$ of Theorem~6.1. Longer paths are deleted there without a gain, so for many such paths our bound can be larger. They also prove $2d^n$ for trees of links, cycles and books, with books of at least four pages attached in any way, and books of two or three pages under restrictions (\lean{BOOKS.md}, \lean{dense-small-books}). These results allow some links without a subdivision, which Theorem~6.1 does not. In Theorem~6.1 the graph $H$ is arbitrary. For list colourings with lists of $k$ colours of a graph with $n$ vertices and $m\le(k-1)n$ edges, Dahlberg, Kaul and Mudrock \cite[Proposition~14]{DKM} prove at least $k^{\,n-m/(k-1)}$ colourings if there is always one; see also \cite{KM}. Such bounds use the number of edges of the graph, not the degrees of the labels. The proof follows Gurvits's method \cite{Gu,LaS}.

\lead{Section 7.} We found no earlier count for conflicts between two colours. In \cite{CaK,CaH} the two classes of a bipartite graph are unions of rows; here every row contains both colours.

\lead{Section 8.} For two groups of three rows, science-prince has two results with written proofs. If no label, on either side, has more than $\kappa d$ neighbours in a single row, there are at least $\frac{2302}{1125}d^6$ choices for $\kappa=\frac{17}{20}$, and at least $\frac{49}{18}d^6$ for $\kappa=\frac34$ \cite[\lean{bilateral-spreading}]{SPe}. If every label of one group has all its neighbours in one row, there are at least $2d^6$ \cite[\lean{one-sided-3x3}]{SPe}. Both allow degrees below $d$. By Lemma~2.1 the bound $2d^6$ holds for all six-row graphs. Theorem~8.1 is for any number of rows. Lower bounds for permanents by capacities are due to Gurvits; we found none for a product of random column sums.

\lead{Section 9.} The polytope of a perfect graph is due to Chv\'atal \cite{Ch}. For line graphs of bipartite graphs, which are perfect, Proposition~9.3 is the inequality of Schrijver and Gurvits \cite{Sch,Gu}. Dyer, Jerrum, M\"uller and Vu\v skovi\'c \cite{DJMV} go from these graphs to larger classes of graphs without odd holes in another question, the approximate counting of independent sets by algorithms. We found no earlier version of Proposition~9.3 or Theorem~9.1.

\lead{Section 10.} The degrees of a label into single groups or blocks replace its total degree here. For existence the local degrees of \cite{LS,GS,KK} play this role; we found no count of this kind, and no earlier version of~(10.1). For groups that are paths, so that the rows form cycles through one common row, science-prince proves $\IT(G)\ge3\cdot2^{k-2}d^n$ for $k\ge2$ cycles, if a label has at most $d$ neighbours in all \cite[\lean{PROGRESS.md}, Section~6]{SPa}. That is more than Theorem~10.1 gives, under a stronger hypothesis. For the tensor power trick see \cite{CFS} and the references there. Theorem~10.5 without weights is \cite[8.5]{CP}; BeiningWu \cite{BW} proved it before if every label has neighbours in at most one other row. In Lemma~10.6 the last step is the inequality of Schrijver and Gurvits \cite{Sch,Gu}, in the form of Proposition~9.3. We made no search for earlier versions of the lemma.

\lead{Appendix A.} Choices with free labels are the independent sets of $G$ with every row made complete, so $Z(w,\zeta)$ is the partition function of the hard-core model with different fugacities, times the product of the free weights. To bound its logarithmic derivative in a fugacity and to integrate is a common method, for example in \cite{DJPR}. In Theorem~A.3 only one row has to satisfy the bound for the derivative at each point. Lee and Seo \cite[Theorem~1.1]{LSe} prove a lower bound for all graphs and all fugacities in terms of the degrees. For $w=1$ and all $z_i=z$ it gives $Z(w,\zeta)\ge z^n(1+3/z)^{2n/3}$, for all graphs with degrees at most~$d$. This tends to $0$ for $z\to0$, so it gives no bound for $\IT(G)$, while (A.1), where it holds, gives $d^n$. We found no earlier version of Theorems~A.3 to~A.5, by a few searches on the web on 24~December 2026.

\lead{Tests.} We compared the statements and their main steps with exact counts for small random systems and for systems found by local search for a small count. Inequality~(3.1): $1{,}500$ systems with $n\le5$, $d\le3$, for all orders. Theorem~A: $69{,}373$ systems with $3$ to $6$ rows and $d\le3$ that satisfy the condition in~(b), in floating point (\lean{layers.py}). Theorem~4.1: $5{,}000$ systems, all averaging steps. Theorem~5.1: $3{,}255$ removals of a row. Lemma~6.2, before the bounds are combined: $877{,}444$ cases; Theorem~6.1: systems with up to $16$ rows and $d\le3$. Theorem~7.1: up to six rows. Theorem~8.1: up to eight rows, $d\le4$, and Lemma~8.3 for $30{,}000$ random matrices, in floating point. There was no violation. The bounds of Section~10.1 and the weighted bound for forests were tested on $3{,}000$ random systems each, in exact fractions (\lean{check_one_row.py}). Theorem~A.4 and its main steps were tested on $120$ random forests of two to four rows, in floating point, and Theorem~A.5 on $1{,}500$ random systems in all orders, in exact fractions (\lean{three_proofs.py}). The second reader of Section~10 tested Theorem~10.4(b) on $12{,}766$ graphs with $d=2$ and Proposition~10.3 on $7{,}677$ glued pairs of them, in floating point. The second reader of version~1 repeated such tests for Sections~3 to~8 with programs of their own, and tested Proposition~9.3 at $691$ points of $250$ random perfect systems, in floating point, also without a violation. Such tests support the statements but prove nothing.

\stitle{12}{Open questions}

\entry{1}{What is the largest $c$ such that $c_i\le c$ for all rows implies $\IT(G)\ge2d^n$? The conjecture says that every $c$ is allowed, since the degrees are at most $d$; the method of Section~3 stops below $1.74$.}
\entry{2}{Can all rows with two partners and more than $d^2$ conflicts to one of them be added to Theorem~4.1? The end of Section~4 has partial answers.}
\entry{3}{Is $\IT(G)\ge2d^n$ in Theorem~6.1 also if some edges of $H$ are not subdivided? For all sets of such edges this is the conjecture. The larger bound $2^{m-k}d^n$ then fails: for the complete graph on $6$ rows $m-k=9$, but there are only $(2d)^6$ choices.}
\entry{4}{Is $\IT(G)\ge2^{\,m-k+1}d^n$ in Theorem~6.1? This is true for $m=k$, and by \cite{SPa} for two rows joined by paths of length $2$. It would be sharp if $H$ has a cycle through all vertices and the other $m-k$ paths have length $2$ or $3$: take the ring on the rows of this cycle, and let the one or two inner rows of each other path have conflicts only with each other. They can have exactly $2d$ or $2d^2$ choices.}
\entry{5}{Can the condition in Theorem~7.1 on single rows be weakened to include the ring?}
\entry{6}{Does Theorem~8.1 hold for all bipartite graphs of rows, or at least if degrees below $d$ are allowed?}
\entry{7}{Is $\IT(G)\ge2d^n$ whenever the graph $K$ of Section~9 is perfect? The end of that section says what a counterexample would look like.}
\entry{8}{Does (10.1) hold for every row of every system with loads at most~$1$? The first open case has five rows. Does the bound (10.3) with weights hold for three rows that are all linked?}
\entry{9}{Does the product inequality of Appendix~B hold for a cycle of rows?}

\lead{Lean.} Theorems~A, 3.1, 3.2, 3.3, 4.1, 4.3, 4.4, 9.1 and~10.5 and the parts of Theorems~10.1 and~10.4 named in the text are proved in Lean~4 with Mathlib. There is no \lean{sorry} and no added axiom; the proofs use the three standard axioms. The folders in the \href{https://github.com/Sinity/independent-transversals}{repository} are \lean{lean-layered-rows} for Theorem~A, \lean{lean-diffuse-rows} for Theorem~3.1, \lean{lean-simple-rows} for the theorems of Section~4 and Theorem~3.3, \lean{lean-perfect-rows} for Theorem~9.1, \lean{lean-weighted-classes} for Theorem~3.2, for the case of a single block in Theorem~10.4(b) and for Theorem~10.5, and \lean{lean-factor-two} for the rest. The proof of Theorem~9.1 in Lean includes Proposition~9.3 and Chv\'atal's theorem on the polytope of a perfect graph. The condition $S\ge6$ is not stated there, but follows at once from \lean{perfect_graph}. Lemma~9.2, the gluing of perfect graphs and the example of Section~9 are not in Lean. Theorem~4.1 is in Lean for graphs; its proof for systems is written. Not stated in Lean are the inequality for $E$ and $F$ after Theorem~A, the comparison with Lin and Mudrock in Section~3.2, the gluing of blocks by Proposition~10.3, and Lemma~10.6 in the form with entropies. Everything else that is new in this paper has written proofs only. The proofs of Theorems~3.1 and~3.2 in Lean do not use Theorem~A; that of Theorem~3.1 pairs every order of the rows with the reverse order and needs no extreme points.
\begin{leantable}
\lean{layers}, \lean{layers_core}&Theorem A(a)\\
\lean{exists_layers}, \lean{layers_closed}&Theorem A(b)\\
\lean{two_mul_pow_le_of_sum_link_le}, \lean{pow_mul_exp_le_of_sum_link_le}&Theorem 3.1\\
\lean{two_mul_pow_le_of_link_le_half} &3.1, links $\le d/2$\\
\lean{core}, \lean{core_seven}&Theorem 3.2\\
\lean{free_labels}, \lean{free_labels_two_mul}, \lean{free_labels_masses}&Theorem 3.3\\
\lean{simple_rows}&Theorem 4.1\\
\lean{nested}, \lean{nested_masses}&Theorem 4.3\\
\lean{single_label}&Theorem 4.4\\
\lean{perfect_graph}, \lean{perfect_masses}, \lean{perfect}, \lean{perfect_few_conflicts}, \lean{perfect_spread}&Theorem 9.1\\
\lean{geometric_mean}, \lean{geometric_mean_masses}&(10.1) for $n\le3$\\
\lean{hub}, \lean{hub_masses}&10.1, small groups\\
\lean{forest}, \lean{forest_masses}&10.4, forests\\
\lean{perfect_weights}&10.4(b), one block\\
\lean{components_weights}, \lean{components}&Theorem 10.5\\
\lean{matchings}, \lean{capacity}&for Lemma 10.6\\
\end{leantable}

\stitle{A}{Two approaches that fail in general}

Two ideas for a proof looked good in many tests and then failed. We give the counterexamples, since each of them closes a natural way. Neither is a counterexample to the conjecture. Sections~A.3 to~A.5 prove what remains of the two ideas: the first works for forests of rows, the second for three rows.

\subsection*{A.1\quad One good row}

Give every label $v$ a weight $w_v>0$, and give every row $i$ a \emph{free label} without conflicts, of weight $\zeta_i>0$. A choice now takes one label or the free label in every row. Let $Z(w,\zeta)$ be the sum over the choices without a conflict of the product of the weights, divided by $d^n$, and let $\gamma_i$ be the geometric mean of the $2d$ weights $w_v$ in row~$i$. For long rings the natural bound is
\begin{equation}\tag{A.1}
Z(w,\zeta)\ \ge\ \prod_i\gamma_i\,\lambda\!\left(\frac{\zeta_i}{d\gamma_i}\right),\qquad \lambda(z)\ge1,\quad\lambda(z)+\lambda(z)^{-1}=2+z .
\end{equation}
For $w=1$ and $\zeta\to0$ it gives $\IT(G)\ge d^n$. The weights are \emph{flat} if, in a random choice with probability proportional to its weight, all $2d$ labels of a row are equally likely, for every row. Let $\pi_i$ be the probability that row $i$ takes its free label. In a flat system call the row $i$ \emph{good} if
\[
\pi_i\ \le\ \frac z{\sqrt{z^2+4z}}\,,\qquad z=\frac{\zeta_i}{d\gamma_i}.
\]
The right side is the derivative of $\log\lambda(z)$ in $\log z$. So in a good row the left side of (A.1), as a function of $\zeta_i$, does not grow faster than the right side. The idea was to find a good row in every flat system and to let its $\zeta_i$ grow until the row plays no role.

\stmt[clay]{THEOREM A.1}There is a graph with four rows of four labels and $d=2$, and there are flat weights for it, such that no row is good.\upr

\pf Let every row consist of the labels $Y,Y',x,f$. Join both labels $Y,Y'$ of row $1$ to both of row~$2$, and the same for the rows $3$ and~$4$. Join the label $x$ of row $1$ and that of row $2$ to the labels $x$ of rows $3$ and~$4$. All degrees are at most~$2$. The four rows are equivalent. Give $Y,Y',x,f$ the weights $y,y,s,1$, and every free label the weight~$\zeta$. Let $c=1+\zeta$. The weighted number of choices in the rows $1,2$ is $T=(2y+s+c)^2-4y^2$, and without the labels $x$ it is $O=c^2+4yc$. If the rows $1$, $2$ use no~$x$, the other two rows are free, and otherwise they use no~$x$. So the weighted numbers of choices that contain a given label of row~$1$ are
\[
W_f=(2y+c)T+sO,\qquad W_x=s(2y+s+c)O,\qquad W_Y=y(cT+sO),
\]
and $\zeta W_f$ for the free label. The weights are flat if $W_f=W_x=W_Y$, and then $\pi=\zeta/(4+\zeta)$ in every row.

Put $s=\varSigma/\zeta$ and $y=\eta/\zeta^2$. For $\zeta\to0$, with $\varSigma$ and $\eta$ in a compact set of positive numbers,
\begin{align*}
\frac{W_f}{8y^2s}&=1+\zeta\Bigl(\frac1\varSigma+\frac\varSigma{4\eta}\Bigr)+O(\zeta^2),\\
\frac{W_x}{8y^2s}&=1+\zeta\Bigl(1+\frac\varSigma{2\eta}\Bigr)+O(\zeta^2),\\
\frac{W_Y}{8y^2s}&=1+\zeta\Bigl(1+\frac1{2\varSigma}+\frac\varSigma{8\eta}\Bigr)+O(\zeta^2).
\end{align*}
The three brackets are equal exactly for $\varSigma=\frac23$, $\eta=\frac13$. In the variables $1/\varSigma$ and $\varSigma/\eta$ the two equations are linear with determinant~$\frac14$. So by the implicit function theorem there are flat weights for all small $\zeta>0$, with $s\sim\frac2{3\zeta}$ and $y\sim\frac1{3\zeta^2}$.

Here $\gamma=(y^2s)^{1/4}$ and $z=\zeta/(2\gamma)$. The condition for a good row is the same as $z\ge4\pi^2/(1-\pi^2)=\zeta^2/(4+2\zeta)$, that is,
\[
y^2s\ \le\ \Bigl(1+\frac2\zeta\Bigr)^4 .
\]
But $y^2s\sim\frac2{27}\zeta^{-5}$, which is larger for all small~$\zeta$.\pmark

How small $\zeta$ has to be can be computed exactly. The program \lean{no_good_row.py} encloses flat weights in rational intervals; for $\zeta=\frac1{250}$ the quotient $y^2s/(1+2/\zeta)^4$ is larger than $1.22$. The example does not violate (A.1) as far as we know, and it says nothing about weights $w=1$.

\subsection*{A.2\quad Filling the rows against an opponent}

Fix an order of the rows of a system. For a label $x$ and a later row $q$ let $k_q(x)$ be the load of $x$ from row~$q$. Fill the rows in this order, but forget which labels are blocked, and keep only the \emph{budget} $R_q$ of every later row, the sum of $k_q(x)$ over the labels $x$ chosen so far. When row $t$ is due, an opponent removes parts of its labels, of total mass at most~$R_t$. Then one sums over the labels, with the masses that are left. Formally, the value from row $t$ on is
\begin{equation}\tag{A.2}
V_t(R)=\min_{r}\ \sum_{x}(m_x-r_x)\,V_{t+1}\bigl(R+k(x)\bigr),\qquad 0\le r_x\le m_x,\quad\sum_xr_x\le R_t,
\end{equation}
with the sum over the labels of row $t$, $V_{n+1}=1$, and $D=V_1(0)$ is the value of the game. In reality the labels chosen before leave in row $t$ the masses $m_xf_x$, where $f_x$ is the product of the factors $1-t_{ux}$ over these labels~$u$. As $1-f_x\le\sum_ut_{ux}$, the removed masses $m_x(1-f_x)$ have sum at most~$R_t$, so they are a possible move of the opponent. By induction from the last row, $D\le Z$. For the ring $D=2$. So $D\ge2$ for all systems, in some order, would prove the conjecture.

\stmt[clay]{THEOREM A.2}There is a system with $14$ rows in which all loads are exactly~$1$, and an order of its rows, with $D=0$. For this system $Z>276$.\upr

\pf The rows come in four levels, described by the complete graph $K_4$ on four points (Table~A.1). Two rows of consecutive levels are linked if the matching contains the edge, or the edge contains the point; all points are linked to the last row.
\par\addvspace{6pt}\noindent\begin{minipage}{\linewidth}\begin{center}\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llll@{}}\toprule
\textsf{\textbf{Level}}&\textsf{\textbf{Rows}}&\textsf{\textbf{Labels and masses}}&\textsf{\textbf{Strengths to the next level}}\\\midrule
$0$&the $3$ perfect matchings&$x$: $2$&$t_{xB}=\frac12$, $t_{xA}=\frac16$\\
$1$&the $6$ edges&$B$: $\frac12$, $A$: $\frac32$&$t_{AB'}=\frac29$, $t_{AA'}=\frac19$\\
$2$&the $4$ points&$B'$: $1$, $A'$: $1$&$t_{A'y}=\frac14$\\
$3$&one row&$y$: $2$&\\\bottomrule
\end{tabular}\end{center}
\tabcap{A.1}{The system with $14$ rows. All other strengths are $0$.}\end{minipage}\par\addvspace{6pt}
A label $x$ has load $\frac12\cdot\frac12+\frac32\cdot\frac16=\frac12$ from each of two rows, and $A$ has load $\frac29+\frac19=\frac13$ from each of its two points. The loads are
\begin{gather*}
x:\ 2\cdot\tfrac12=1,\qquad B:\ 2\cdot\tfrac12=1,\qquad A:\ 2\cdot\tfrac16+2\cdot\tfrac13=1,\\
B':\ 3\cdot\tfrac32\cdot\tfrac29=1,\qquad A':\ 3\cdot\tfrac32\cdot\tfrac19+2\cdot\tfrac14=1,\qquad y:\ 4\cdot\tfrac14=1 .
\end{gather*}
Play the levels in order. Every edge lies in one matching, so its row has the budget $\frac12$, and the opponent removes~$B$. Then $A$ is chosen in all six rows. Every point lies on three edges, so its row has the budget $3\cdot\frac13=1$, and the opponent removes~$B'$. Then $A'$ is chosen in all four rows. The last row has the budget $4\cdot\frac12=2$, and nothing is left. So $D=0$. The value $Z=276.86\ldots$ is computed by listing all choices in exact fractions (\lean{fourteen_rows.py}).\pmark

One can first cut the labels into pieces of mass~$\frac12$ with the same strengths, and then these pieces into copies with conflicts of strength $0$ and~$1$, as in the proof of Lemma~2.1. All loads stay~$1$. The game does not see the difference. So the same happens for a graph in which every label has exactly $d$ neighbours. For the same system the reverse order has the value $141.06\ldots$; the question whether some order, which may depend on the labels chosen before, always gives at least~$2$ is open.

\subsection*{A.3\quad One good row would be enough}

We show that the idea of Section~A.1 is sound where good rows exist, and state it for systems. Let every label $a$ of a system have a weight $w_a>0$, and every row $i$ a free label of weight $\zeta_i>0$. The weight of a choice $X$ is the product of the numbers $m_aw_a$ of its labels, of the $\zeta_i$ of its free labels, and of $1-t_{ab}$ over all pairs of its labels. Let $Z(w,\zeta)$ be the sum of the weights of all choices, and put
\[
\gamma_i=\prod_{a\in i}w_a^{m_a/2},\qquad z_i=\frac{\zeta_i}{\gamma_i},\qquad \varrho(z)=\frac z{\sqrt{z^2+4z}} .
\]
For a graph the masses are $1/d$, and $\zeta_i$ is here the free weight of Section~A.1 divided by~$d$; so $z_i$ and $Z(w,\zeta)$ are the same as there, and (A.1) reads $Z(w,\zeta)\ge\prod_i\gamma_i\,\lambda(z_i)$. Consider a random choice with probability proportional to its weight, and let $\pi_i$ be the probability that row $i$ takes its free label. The weights are flat if $\PP(a)=(1-\pi_i)\,m_a/2$ for every label $a$ of every row~$i$. With flat weights, row $i$ is good if $\pi_i\le\varrho(z_i)$.

\wthm{A.3}Let $\mathcal C$ be a class of systems that contains with every system all systems obtained by deleting rows. Suppose that for every system of $\mathcal C$ with at least one row, all flat weights have at least one good row. Then (A.1) holds for all systems of $\mathcal C$, all weights $w>0$ and all $\zeta>0$. In particular every graph in $\mathcal C$ has at least $d^n$ independent transversals.\upr

The theorem has no condition on the loads. By Theorem~A.1 its hypothesis is false for the class of all graphs with degrees at most~$d$.

\pf \emph{Step 1: normalisation.} Both sides of (A.1) are multiplied by the same factor if all weights of a row, with its free label, are multiplied by a constant. So we may assume $\gamma_i=1$, and then $z_i=\zeta_i$. Put $\theta_a=\log w_a$. Then $\theta$ lies in the space $V$ of all vectors with $\sum_{a\in i}m_a\theta_a=0$ for every row~$i$. Let
\[
L(\theta,z)=\log Z(e^\theta,z),\qquad \Phi(z)=\min_{\theta\in V}L(\theta,z)-\sum_i\log\lambda(z_i).
\]
We have to show that $\Phi\ge0$ on $(0,\infty)^n$.

\emph{Step 2: the minimum exists and is flat.} This is standard for sums of exponentials; compare \cite[Lemmas~2.3 and~2.5]{SV}. We give the short proof. $Z$ is a sum of positive multiples of exponentials of linear functions of~$\theta$. Among its terms are the choice of all free labels, with the linear function~$0$, and for every label $a$ the choice of $a$ and otherwise free labels, with the function~$\theta_a$. If $\theta\in V$ tends to infinity, then so does $\max_a\theta_a$, because the weighted means over the rows are~$0$. So $L\to\infty$, and the minimum is attained. The second derivative of $L$ in a direction $\eta$ is the variance of the linear function $\eta(X)$ under the random choice. If it is $0$, then $\eta(X)$ has the same value for all choices, so $\eta_a=0$ for all~$a$. Hence $L$ is strictly convex on~$V$, the minimum is attained at a single point $\theta(z)$, and by the implicit function theorem $\theta(z)$ is smooth in~$z$. The derivative of $L$ in $\theta_a$ is $\PP(a)$. At the minimum it is a multiple $\kappa_im_a$ in every row~$i$, by the definition of~$V$. The sum over the row is $1-\pi_i$, so $\kappa_i=(1-\pi_i)/2$: the weights are flat.

\emph{Step 3: the derivative.} Since $L$ is stationary in $\theta$ on $V$, only the explicit dependence on $z_i$ counts. The derivative of $L$ in $\log z_i$ is~$\pi_i$. With $\lambda=e^t$ we have $2\cosh t=2+z$ and $2\sinh t=\sqrt{z^2+4z}$, so $\log\lambda$ has the derivative $\varrho(z)$ in $\log z$. Hence
\begin{equation}\tag{A.3}
\frac{\partial\Phi}{\partial\log z_i}=\pi_i-\varrho(z_i),
\end{equation}
where $\pi_i$ belongs to the flat weights at~$z$. For a good row this is at most~$0$.

\emph{Step 4: many free labels.} Let $A$ be a set of rows, and let $\Phi_A$ be the function $\Phi$ of the system without these rows; for no rows it is~$0$. The choices with free labels in all rows of $A$ contribute $\prod_{i\in A}z_i$ times the count without~$A$. So
\begin{equation}\tag{A.4}
\Phi(z)\ \ge\ \Phi_A\bigl((z_j)_{j\notin A}\bigr)-\sum_{i\in A}\log\frac{\lambda(z_i)}{z_i},\qquad 1<\frac{\lambda(z)}z\le1+\frac2z .
\end{equation}

\emph{Step 5: induction on the number of rows.} Let $\Phi_A\ge0$ for all nonempty~$A$. Suppose that $\Phi(z^0)=-\delta<0$. Choose $\varepsilon>0$ with $\varepsilon n<\delta$ and put
\[
G(z)=\Phi(z)-\varepsilon\sum_i\frac{z_i}{1+z_i},\qquad K=\{z:\ z_i\ge z_i^0\text{ for all }i,\ G(z)\le G(z^0)\}.
\]
Then $G(z^0)\le-\delta$, and $z^0\in K$. The set $K$ is closed. It is also bounded: otherwise it contains a sequence in which the coordinates in a nonempty set $A$ tend to infinity and the others converge. By (A.4) and $\Phi_A\ge0$ the lower limit of $\Phi$ along it is at least~$0$, so that of $G$ is at least $-\varepsilon n>-\delta$, a contradiction. So $K$ is compact, and it has a point $z^*$ with the largest sum of coordinates. The flat weights at $z^*$ have a good row~$i$. By (A.3), $\partial\Phi/\partial z_i\le0$ there, so $\partial G/\partial z_i<0$. If $z_i$ grows a little, we stay in $K$ and the sum of coordinates grows, a contradiction. Hence $\Phi\ge0$.

\emph{Step 6: the count.} Let $w=1$ and $\zeta\to0$ in (A.1). For a graph the left side tends to $\IT(G)/d^n$, and the right side to~$1$.\pmark

\subsection*{A.4\quad Forests of rows have a good row}

\wthm{A.4}Let a system have loads at most $1$, and let its graph of rows be a forest. With flat weights, every row whose $\pi_i$ is at most the $\pi_j$ of every linked row $j$ is good. So there is always a good row, and (A.1) holds for all weights $w>0$, $\zeta>0$.\upr

For $w=1$ and all $\zeta_i$ equal to $z$ this gives $Z\ge\lambda(z)^n$ on forests. As $\zeta\to0$, (A.1) gives $Z\ge\prod\gamma_i$, for a graph $d^n\prod\gamma_i$ as a bound for the weighted number of choices. There Theorem~10.4 is better by a factor~$2$. What Theorem~A.4 adds are the free labels.

\pf Fix flat weights and a row $i$ as in the theorem. Write $\pi=\pi_i$. Let $\PP'$ and $\E'$ belong to the random choice in the system without row~$i$, with the same weights. For a label $a$ of row $i$ put
\[
h_a=\prod_{j\ne i}\bigl(1-t_{aX_j}\bigr),\qquad \varphi_a=\E'h_a ,
\]
where $t_{aX_j}=0$ if $X_j$ is a free label. In a graph, $h_a$ is $1$ if no neighbour of $a$ is chosen, and otherwise~$0$. We have $\varphi_a>0$, because all other rows may take their free labels.

\emph{Step 1: what good means.} Given that row $i$ takes its free label, the other rows follow~$\PP'$; given that it takes $a$, they follow $\PP'$ with the density $h_a/\varphi_a$. Moreover $\PP(a):\pi=m_aw_a\varphi_a:\zeta_i$. As the weights are flat, $w_a\varphi_a=\zeta_i(1-\pi)/(2\pi)$ for all $a$ in row~$i$. Taking geometric means with the exponents $m_a/2$ we get
\[
z_i=\frac{\zeta_i}{\gamma_i}=\frac{2\pi}{1-\pi}\prod_{a\in i}\varphi_a^{m_a/2}.
\]
Since $\varrho(z)^2=z/(z+4)$, row $i$ is good exactly if $z_i\ge4\pi^2/(1-\pi^2)$, that is, if
\begin{equation}\tag{A.5}
\prod_{a\in i}\varphi_a^{m_a/2}\ \ge\ \frac{2\pi}{1+\pi}.
\end{equation}
We show that every single $\varphi_a$ is at least $2\pi/(1+\pi)$.

\emph{Step 2: a union bound.} In the whole system, $1-h_a\le\sum_jt_{aX_j}$. The weights are flat and $\pi_j\ge\pi$ for the linked rows, so
\[
\E\,h_a\ \ge\ 1-\sum_{j\ne i}\sum_{b\in j}t_{ab}\,\frac{(1-\pi_j)m_b}2\ \ge\ 1-\frac{1-\pi}2=\frac{1+\pi}2 .
\]

\emph{Step 3: the rows given a label of row $i$.} Let $\Psi_a$ be the mean of $h_a$ given that row $i$ does not take its free label. Then row $i$ takes each label $e$ with probability $m_e/2$, and
\[
\Psi_a=\sum_{e\in i}\frac{m_e}2\cdot\frac{\E'[h_ah_e]}{\E'h_e}.
\]
We claim $\Psi_a\le(1+\varphi_a)/2$. Let $J$ be the set of rows linked to $i$. Without row $i$ they lie in different components of the forest, so the $X_j$, $j\in J$, are independent under~$\PP'$. Put $\alpha_j=t_{aX_j}$ and $\chi_j=t_{eX_j}$. For one row
\[
\frac{\E'[(1-\alpha_j)(1-\chi_j)]}{\E'[1-\chi_j]}=1-\frac{\E'[\alpha_j(1-\chi_j)]}{\E'[1-\chi_j]}\ \le\ \E'\bigl[1-\alpha_j(1-\chi_j)\bigr].
\]
The product over $J$ gives, by independence,
\begin{equation}\tag{A.6}
\frac{\E'[h_ah_e]}{\E'h_e}\ \le\ \E'\prod_{j\in J}\bigl(1-\alpha_j+\alpha_j\chi_j\bigr).
\end{equation}
Now fix the $X_j$ and let $e$ vary with the probabilities $m_e/2$. The label $X_j$ has load at most~$1$, so the mean of $\chi_j$ is at most~$\frac12$. (If $X_j$ is a free label, then $\alpha_j=\chi_j=0$.) Number the rows of $J$ as $1,\dots,r$. Changing the factors one after another, and using $1-\alpha_l+\alpha_l\chi_l\le1$, we get
\[
\prod_{j}(1-\alpha_j+\alpha_j\chi_j)-\prod_j(1-\alpha_j)=\sum_{j}\Bigl[\prod_{l<j}(1-\alpha_l+\alpha_l\chi_l)\Bigr]\alpha_j\chi_j\prod_{l>j}(1-\alpha_l)\ \le\ \sum_j\chi_j\,\alpha_j\prod_{l>j}(1-\alpha_l).
\]
The numbers $\alpha_j\prod_{l>j}(1-\alpha_l)$ do not depend on~$e$, and their sum is $1-\prod_j(1-\alpha_j)=1-h_a$. So the mean over $e$ of the product in (A.6) is at most $h_a+\frac12(1-h_a)$. Taking $\E'$ proves the claim.

\emph{Step 4: conclusion.} By Steps 2 and 3
\[
\frac{1+\pi}2\ \le\ \E\,h_a=\pi\varphi_a+(1-\pi)\Psi_a\ \le\ \frac{1-\pi}2+\frac{1+\pi}2\,\varphi_a ,
\]
so $\varphi_a\ge2\pi/(1+\pi)$, and row $i$ is good. A row with the least $\pi_i$ satisfies the condition of the theorem. If rows are deleted, the graph of rows stays a forest and no load grows. So Theorem~A.3 applies.\pmark

\lead{Where cycles enter.} Steps 1, 2 and 4 hold for every system. Only Step~3 uses the forest, in the independence of the rows linked to~$i$. In the example of Theorem~A.1 all pairs of the four rows are linked, and all $\pi_i$ are equal. As no row is good there, the claim $\Psi_a\le(1+\varphi_a)/2$ must fail for at least one label in every row.

\subsection*{A.5\quad Three rows against an opponent}

We return to the game (A.2). For two rows $q,s$ let $K_{qs}=\sum_{x\in q}m_x\,k_s(x)$ be the mass of the conflicts between them; by symmetry of the strengths $K_{qs}=K_{sq}$.

\wthm{A.5}For every system of three rows with loads at most $1$ and for every order of its rows,
\[
D\ \ge\ 8-2(K_{12}+K_{13}+K_{23})\ \ge\ 2 .
\]
This also holds if the second row is chosen only after the label of the first row is known. For the ring of three rows $D=2$.\upr

For three rows $Z\ge2$ is known (Lemma~2.1). The theorem says that the bound $2$ survives if one remembers only the masses of the blocked labels and not which labels they are. For $14$ rows this is false in some orders, by Theorem~A.2.

\pf Call the rows $1,2,3$ in the order in which they are filled. The first row has budget~$0$. Let $x$ be its label, and let $a=k_2(x)$, $b=k_3(x)$ be the budgets it leaves; $a+b\le1$.

\emph{The last row.} Let $y$ be the label of row~$2$. Then row $3$ has the budget $b+k_3(y)\le2$, and its value is the mass that is left, $2-b-k_3(y)\ge0$.

\emph{The second row.} The opponent removes masses $r_y$ with sum at most~$a$. The value of a label is at most $2-b$, so the removed part costs at most $a(2-b)$. Hence the value from row $2$ on is at least
\[
\sum_{y\in2}m_y\bigl(2-b-k_3(y)\bigr)-a(2-b)=(2-a)(2-b)-K_{23}.
\]
This expression does not change if rows $2$ and $3$ are exchanged. So it does not matter which of them comes first, also if this is decided after $x$ is known.

\emph{The first row.} We sum over $x$, using $\sum_xm_xk_2(x)=K_{12}$ and $\sum_xm_xk_3(x)=K_{13}$:
\[
D\ \ge\ \sum_{x\in1}m_x\bigl(4-2a-2b+ab-K_{23}\bigr)=8-2(K_{12}+K_{13}+K_{23})+\sum_{x\in1}m_x\,k_2(x)k_3(x).
\]
The last sum is not negative. As loads are at most $1$ and rows have mass~$2$, the two numbers $K$ that belong to a row have sum at most~$2$. Adding this over the three rows gives $K_{12}+K_{13}+K_{23}\le3$, and $D\ge2$. For the ring $D\le Z=2$.\pmark

\stitle{B}{A product inequality for forests of rows}

This appendix has no new class for Table~1.1. It compares the count with a product over the rows. We use probabilities. In every row $i$ choose a label at random, independently, with any probabilities $x_v$, such that every label is in conflict with labels of total probability at most~$\frac12$. Let $\PP$ be the probability of no conflict, and let $\beta_i$ be the probability that the label of row $i$ is in conflict with a label chosen in another row. Then $\beta_i\le\frac12$.

\cathm{B.1}If the graph of rows is a forest, then for every row $r$
\[
\PP\ \ge\ (1+\beta_r)\prod_i(1-\beta_i).
\]\upr

In particular $\PP\ge\prod_i(1-\beta_i)$, as if the rows were free of conflicts independently of each other. This is a statement about correlation, not a better count: $\beta_i\le\frac12$ gives only $\IT(G)\ge d^n$, while $2d^n$ is elementary for forests. If the bound $\frac12$ for single labels is replaced by any larger number, $\PP\ge\prod(1-\beta_i)$ fails, even for paths of rows. To see this, let $\lambda>\frac12$ and take a path of $2L+1$ rows. In each row of the two arms a class of probability $\lambda$ is completely joined to a class of probability $1-\lambda$ of the next row towards the middle; the middle row has a class of probability $\frac12$ for each arm. All these conflicts have total probability at most $\lambda$ at a label. With $t=\lambda(1-\lambda)<\frac14$ one finds that $\PP/\prod(1-\beta_i)$ is at most a constant times $\bigl(t/(1-2t)^2\bigr)^L$, and $(1-2t)^2-t=(1-t)(1-4t)>0$. For $\lambda=\frac35$ and $41$ rows the quotient is $0.4129\ldots$ (\lean{bound_one_half.py}). We do not know whether the product inequality holds for all graphs of rows; for all graphs it would give $\IT(G)\ge d^n$.

Shearer's bound for the local lemma is exact for variables on a tree \cite[Theorem~6]{HLL}. It uses the probabilities of the conflicts on the single links. Theorem~B.1 uses the numbers $\beta_i$, and neither bound contains the other. For random colourings Farr and McDiarmid \cite{McD} proved an inequality in the other direction: the probability that all colour classes are independent is at most the product of the probabilities for the single classes.

\lead{Proof: the induction hypothesis.} We may take a tree with root~$r$, since both sides multiply over components, and $1+\beta_r$ is used only once. Write $x(A)$ for the probability of a set $A$ of labels of a row. For a label $a$ and a row $j$ let $N_j(a)$ be the set of labels of row $j$ in conflict with~$a$, and $q_j(a)=x(N_j(a))$. For a row $w$ and a label $a$ of $w$ let $\varphi(a)=\prod(1-q_j(a))$ over the children $j$ of~$w$, let $\nu(a)=x_a\varphi(a)$, let $\nu(A)$ be the sum of $\nu$ over a set~$A$, also for the whole row~$w$, and let $c_w=1-\nu(w)$, the probability of a conflict between $w$ and a child. If $v$ is the parent of~$w$, then
\begin{equation}\tag{B.1}
\varphi(a)\ \ge\ 1-\sum_jq_j(a)\ \ge\ \tfrac12+q_v(a).
\end{equation}
For a set $A$ of labels of $w$ let $W_w(A)$ be the probability that the label of $w$ lies in $A$ and that there is no conflict among $w$ and the rows below it, divided by the product of $1-\beta_j$ over the rows $j$ below~$w$. We show by induction from the leaves, for every row $w$ and every set $A$ of its labels with $x(A)\ge\frac12$,
\begin{equation}\tag{B.2}
W_w(A)\ \ge\ (1+c_w)\,\nu(A).
\end{equation}
For the root and all its labels, $\nu(r)=1-\beta_r$ and $c_r=\beta_r$, so this is the theorem. For a leaf there is equality.

\lead{The induction step.} Let $v$ have the children $1,\dots,k$, and let $S$ be a set of labels of $v$ with $x(S)\ge\frac12$. Given the label $a$ of $v$, the parts below the children are independent, and the label of the child $j$ must avoid $N_j(a)$, which has probability at most~$\frac12$. So (B.2) for the children gives
\[
W_v(S)\ \ge\ \sum_{a\in S}x_a\prod_j\varrho_j(a),\qquad \varrho_j(a)=\frac{(1+c_j)\,\nu(j\setminus N_j(a))}{1-\beta_j},
\]
where $j\setminus N$ are the labels of row $j$ outside~$N$. Let $e_j$ be the probability of a conflict between $v$ and~$j$, and write $\varrho_j(a)=(1-q_j(a))(1+e_j+\kappa_j(a))$. Let $P_j$ be the sum of $x_a\prod_{i\le j}\varrho_i(a)\prod_{i>j}(1-q_i(a))$ over $a\in S$. Then $P_0=\nu(S)$, and up to a positive factor that does not depend on~$a$, $P_j-(1+e_j)P_{j-1}$ is
\[
\sum_{a\in S}x_a\,\mu_j(a)\,(1-q_j(a))\,\kappa_j(a),\qquad \mu_j(a)=\prod_{i<j}\Bigl(1-\frac{\nu(N_i(a))}{\nu(i)}\Bigr)\prod_{i>j}(1-q_i(a)) .
\]
We have $\frac13\le\mu_j(a)\le1$. For by (B.1) $\nu(i\setminus N_i(a))\ge\frac12(1-q_i(a))$, and $\nu(N_i(a))\le q_i(a)$, so every factor is at least $\frac{1-q_i}{1+q_i}$. From $\frac{(1-x)(1-y)}{(1+x)(1+y)}\ge\frac{1-x-y}{1+x+y}$ and $\sum q_i(a)\le\frac12$ the product is at least $\frac13$. So it is enough to show, for one child $w$ of $v$ and with $q=q_w$, $e=e_w$, $\kappa=\kappa_w$,
\begin{equation}\tag{B.3}
\sum_{a\in S}x_a\,(1-q(a))\,\psi(\kappa(a))\ \ge\ 0,\qquad\psi(t)=\min\bigl(t,\tfrac t3\bigr).
\end{equation}
Then $W_v(S)\ge P_k\ge\prod_j(1+e_j)\,\nu(S)\ge(1+c_v)\,\nu(S)$, since $c_v\le\sum e_j$.

\lead{One link.} For a label $b$ of $w$ put $\vartheta_b=1-\varphi(b)$, so $0\le\vartheta_b\le\frac12-q_v(b)$ by (B.1). Let $c=c_w=\sum_bx_b\vartheta_b$, let $\xi_a$ be the sum of $x_b\vartheta_b$ over $b\in N_w(a)$, and $\bar\xi=\sum_ax_a\xi_a$. Then $1-\beta_w=1-c-e+\bar\xi>0$ and $\nu(w\setminus N_w(a))=1-c-q(a)+\xi_a$. Hence $(1-\beta_w)(1-q(a))\kappa(a)$ equals
\[
Y_a=\alpha\,(1-q(a))-c(1+c)\,q(a)+(1+c)\,\xi_a,\qquad\alpha=c(1-c)+e(c+e)-(1+e)\bar\xi,
\]
and (B.3) says $\sum_{a\in S}x_a\psi(Y_a)\ge0$. Because $\vartheta_b\le\frac12$ inside and outside $N_w(a)$, every point $(q(a),\xi_a)$ lies in the polygon
\[
\Pi_c=\bigl\{(q,\xi):\ 0\le q\le\tfrac12,\ \ 0\le\xi\le\tfrac q2,\ \ \xi\le c,\ \ c-\xi\le\tfrac{1-q}2\bigr\},\qquad0\le c\le\tfrac12 .
\]
From now on we use only this.

\lead{Labels outside $S$.} They enter only through~$\alpha$. Let $e_S$, $\xi_S$ be the sums of $x_aq(a)$ and $x_a\xi_a$ over $S$, and $\tau$ the sum of $x_a\xi_a$ over the labels outside~$S$. For fixed $\bar\xi$, $\alpha$ increases in $e$ as long as $\bar\xi\le\frac e2$. As $q\ge2\xi$, we have $\alpha\ge\alpha'$, the value of $\alpha$ at $e'=e_S+2\tau$ and $\bar\xi=\xi_S+\tau$. Since $Y_a$ increases in $\alpha$, we may replace $\alpha$ by~$\alpha'$. We keep $0\le\tau\le\min(c,\frac14)(1-x(S))$. Also $\alpha'\ge0$: as $\bar\xi\le\min(c,\frac{e'}2)$, it is at least $e'^2-c^2\ge0$ for $c\le\frac{e'}2$, and at least $c(1-c+e')+\frac12e'^2-\frac12e'\ge\frac34e'^2$ for $\frac{e'}2\le c\le\frac12$.

\lead{Labels in $S$.} The function $\psi$ is concave and $Y$ is affine in $(q,\xi)$. If we write each point as a mean of vertices of $\Pi_c$ and split the label in the same way, then $e_S$, $\xi_S$ and $\alpha'$ stay the same and the sum does not increase. So all points are vertices. A label at the vertex $(0,0)$ has $Y=\alpha'\ge0$. Moving it out of $S$ lowers the sum and only enlarges the range of~$\tau$. So either $S$ has no label at $(0,0)$, or $x(S)=\frac12$. Let $w_0,\dots,w_3$ be the probabilities of the vertices in~$S$. The other vertices and the values of $Y$ are, with $h=(1+c)(1-2c)$:
\begin{center}\small\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lllll@{}}\toprule
&&$w_1$&$w_2$&$w_3$\\\midrule
$c\le\frac14$&vertex&$(\frac12,0)$&$(\frac12,c)$&$(2c,c)$\\
&$Y$&$\frac12(\alpha'-c-c^2)$&$\frac12(\alpha'+c+c^2)$&$(1-2c)(\alpha'+c+c^2)$\\
$c\ge\frac14$&vertex&$(1-2c,0)$&$(\frac12,c-\frac14)$&$(\frac12,\frac14)$\\
&$Y$&$c(2\alpha'-h)$&$\frac14(2\alpha'-h)$&$\frac14(2\alpha'+h)$\\\bottomrule
\end{tabular}\end{center}
If no value is negative, we are done. Otherwise the negative ones are exactly that of $w_1$ for $c\le\frac14$, and those of $w_1,w_2$ for $c\ge\frac14$. As $\psi(Y)=Y$ for them and $\frac13Y$ for the others, we need
\[
w_0\alpha'+3w_1Y_1+w_2Y_2+w_3Y_3\ge0\quad(c\le\tfrac14),\qquad w_0\alpha'+3w_1Y_1+3w_2Y_2+w_3Y_3\ge0\quad(c\ge\tfrac14).
\]

\lead{The computation.} The left sides are polynomials in $c$, $w_0,\dots,w_3$ and~$\tau$. There are two cases for the domain: $w_0+\dots+w_3=\frac12$, or $w_0=0$ and $\frac12\le w_1+w_2+w_3\le1$. Each domain is the image of the cube $[0,1]^5$ under a simple polynomial map, for example $w_1=\frac12x_1$, $w_2=\frac12(1-x_1)x_2$, $w_3=\frac12(1-x_1)(1-x_2)x_3$, $\tau=\frac12\min(c,\frac14)x_5$ in the first case, with $c=\frac14x_4$ or $c=\frac14(1+x_4)$. So we get four polynomials on the cube, of degree at most $3$ in each variable. All their Bernstein coefficients, $2{,}880$ exact fractions, are nonnegative, so the polynomials are nonnegative on the cube. The program \lean{forest_certificate.py} computes them. A second program, by another agent, finds them by interpolation from the values of $Y$ and agrees.\pmark

\references
\bibentry{BKO}{P.~Buys, R.~J.~Kang and K.~Ozeki, \emph{Reconfiguration of independent transversals}, Random Structures Algorithms \textbf{67} (2025), e70025, \href{https://doi.org/10.1002/rsa.70025}{doi:10.1002/rsa.70025}; \href{https://arxiv.org/abs/2407.04367}{arXiv:2407.04367}.}
\bibentry{BW}{BeiningWu, notes 2903030, 2903033 and 2903175 on the \href{https://lefttosolve.com/p/independent-transversals-count-at-twice-maximum-degree}{Left to Solve problem page}, 19~December 2026.}
\bibentry{CaH}{S.~Cambie, P.~Haxell, R.~J.~Kang and R.~Wdowinski, \emph{A precise condition for independent transversals in bipartite covers}, SIAM J.\ Discrete Math.\ \textbf{38} (2024); \href{https://arxiv.org/abs/2308.14778}{arXiv:2308.14778}.}
\bibentry{CaK}{S.~Cambie and R.~J.~Kang, \emph{Independent transversals in bipartite correspondence-covers}, \href{https://arxiv.org/abs/2009.05428}{arXiv:2009.05428}.}
\bibentry{CFS}{D.~Conlon, J.~Fox and B.~Sudakov, \emph{An approximate version of Sidorenko's conjecture}, \href{https://arxiv.org/abs/1004.4236}{arXiv:1004.4236}.}
\bibentry{Ch}{V.~Chv\'atal, \emph{On certain polytopes associated with graphs}, J. Combin. Theory Ser.~B \textbf{18} (1975), 138--154, \href{https://doi.org/10.1016/0095-8956(75)90041-6}{doi:10.1016/0095-8956(75)90041-6}.}
\bibentry{CFL}{A.~Crane, C.~Feghali, F.~Lucke, B.~D.~Sullivan and M.~J.~Warr, \emph{Greedy coloring and simple exponential strengthenings of Brooks-type theorems}, \href{https://arxiv.org/abs/2610.14374}{arXiv:2610.14374}, 2026.}
\bibentry{CHKW}{W.~Cames van Batenburg, P.~Haxell, R.~J.~Kang and R.~Wdowinski, \emph{Supersaturation and reconfiguration diameter of independent transversals}, \href{https://arxiv.org/abs/2611.21966}{arXiv:2611.21966}, 2026.}
\bibentry{CP}{Sinity, \emph{Counting independent transversals at twice the maximum degree}, version~13, 2026, \href{https://github.com/Sinity/independent-transversals/blob/master/paper/independent-transversals.pdf}{paper and code}. Numbers of theorems refer to this version.}
\bibentry{CRST}{M.~Chudnovsky, N.~Robertson, P.~Seymour and R.~Thomas, \emph{The strong perfect graph theorem}, Ann. of Math. \textbf{164} (2006), 51--229; \href{https://arxiv.org/abs/math/0212070}{arXiv:math/0212070}.}
\bibentry{DJMV}{M.~Dyer, M.~Jerrum, H.~M\"uller and K.~Vu\v skovi\'c, \emph{Counting weighted independent sets beyond the permanent}, \href{https://arxiv.org/abs/1909.03414}{arXiv:1909.03414}.}
\bibentry{DJPR}{E.~Davies, M.~Jenssen, W.~Perkins and B.~Roberts, \emph{On the average size of independent sets in triangle-free graphs}, \href{https://arxiv.org/abs/1606.01043}{arXiv:1606.01043}.}
\bibentry{DKM}{S.~L.~Dahlberg, H.~Kaul and J.~A.~Mudrock, \emph{A polynomial method for counting colorings of sparse graphs}, \href{https://arxiv.org/abs/2312.11744}{arXiv:2312.11744}.}
\bibentry{FHM}{J.~Fox, X.~He and F.~Manners, \emph{A proof of Tomescu's graph coloring conjecture}, \href{https://arxiv.org/abs/1712.06067}{arXiv:1712.06067}.}
\bibentry{GS}{S.~Glock and B.~Sudakov, \href{https://doi.org/10.1016/j.jctb.2022.01.004}{\emph{An average degree condition for independent transversals}}, J.\ Combin.\ Theory Ser.~B \textbf{154} (2022), 370--391; \href{https://arxiv.org/abs/2003.01683}{arXiv:2003.01683}.}
\bibentry{GT}{D.~Galvin and P.~Tetali, \emph{On weighted graph homomorphisms}, \href{https://arxiv.org/abs/1206.3160}{arXiv:1206.3160}. The paper names the earlier work of J.~Kahn.}
\bibentry{Gu}{L.~Gurvits, \emph{Unleashing the power of Schrijver's permanental inequality with the help of the Bethe approximation}, \href{https://arxiv.org/abs/1106.2844}{arXiv:1106.2844}, 2011.}
\bibentry{H01}{P.~Haxell, \href{https://doi.org/10.1017/S0963548301004758}{\emph{A note on vertex list colouring}}, Combin.\ Probab.\ Comput. \textbf{10} (2001), 345--347.}
\bibentry{HLL}{K.~He, L.~Li, X.~Liu, Y.~Wang and M.~Xia, \emph{Variable version Lov\'asz local lemma: beyond Shearer's bound}, \href{https://arxiv.org/abs/1709.05143}{arXiv:1709.05143}.}
\bibentry{HS}{D.~G.~Harris and A.~Srinivasan, \emph{Algorithmic and enumerative aspects of the Moser--Tardos distribution}, \href{https://arxiv.org/abs/1507.02674}{arXiv:1507.02674}, Proposition~7.5.}
\bibentry{KM}{H.~Kaul and J.~A.~Mudrock, \emph{Counting packings of list-colorings of graphs}, \href{https://arxiv.org/abs/2401.11025}{arXiv:2401.11025}, 2024.}
\bibentry{KK}{R.~J.~Kang and T.~Kelly, \href{https://doi.org/10.1002/rsa.21051}{\emph{Colorings, transversals, and local sparsity}}, Random Structures Algorithms \textbf{61} (2022), 173--192; \href{https://arxiv.org/abs/2003.05233}{arXiv:2003.05233}.}
\bibentry{LaS}{M.~Laurent and A.~Schrijver, \href{https://doi.org/10.4169/000298910X523380}{\emph{On Leonid Gurvits's proof for permanents}}, Amer.\ Math.\ Monthly \textbf{117} (2010), 903--911.}
\bibentry{LSe}{J.~Lee and J.~Seo, \emph{Lower bounds for multivariate independence polynomials and their generalisations}, \href{https://arxiv.org/abs/2602.02450}{arXiv:2602.02450}, 2026.}
\bibentry{LM}{E.~Lin and J.~A.~Mudrock, \emph{Lower bounds on the DP color function via degeneracy}, \href{https://arxiv.org/abs/2612.22875}{arXiv:2612.22875}, 2026.}
\bibentry{LS}{P.-S.~Loh and B.~Sudakov, \href{https://doi.org/10.1016/j.jctb.2007.02.003}{\emph{Independent transversals in locally sparse graphs}}, J.\ Combin.\ Theory Ser.~B \textbf{97} (2007), 904--918; \href{https://arxiv.org/abs/0706.2124}{arXiv:0706.2124}.}
\bibentry{McD}{C.~McDiarmid, \href{https://doi.org/10.1017/S096354830000016X}{\emph{On a correlation inequality of Farr}}, Combin.\ Probab.\ Comput. \textbf{1} (1992), 157--160. We read only the abstract.}
\bibentry{Sch}{A.~Schrijver, \href{https://doi.org/10.1006/jctb.1997.1798}{\emph{Counting 1-factors in regular bipartite graphs}}, J.\ Combin.\ Theory Ser.~B \textbf{72} (1998), 122--135. Cited after \cite{Gu}.}
\bibentry{SPa}{science-prince, ai-math-research-2026, \href{https://github.com/science-prince/ai-math-research-2026/pull/275}{pull request \#275} (merged; \lean{PROGRESS.md}, \lean{all-cactus}, \lean{BOOKS.md} in \lean{book-blocks}, \lean{dense-small-books}, \lean{three-internal}, \lean{DENSE_CLUSTER.md} and \lean{single-ear-masked}), 2026.}
\bibentry{SPc}{science-prince, ai-math-research-2026, \href{https://github.com/science-prince/ai-math-research-2026/pull/296}{pull request \#296} (open; \lean{apex-forest-bound} and \lean{seven-rank-cycle-disconnected}), 2026.}
\bibentry{SPe}{science-prince, ai-math-research-2026, folder \href{https://github.com/science-prince/ai-math-research-2026/tree/main/research/independent-transversals}{\lean{research/independent-transversals}} (notes of 21~December, named in the text without the date), 2026.}
\bibentry{SR}{Sinity, \emph{Counting independent transversals: maximum degree two, or at most seven rows}, 2026, \href{https://github.com/Sinity/independent-transversals/blob/master/paper/degree-two-or-seven-rows.pdf}{paper and code}; \href{https://hexagonmath.org/2612.06302}{Hexagon 2612.06302}.}
\bibentry{SV}{M.~Singh and N.~K.~Vishnoi, \emph{Entropy, optimization and counting}, \href{https://arxiv.org/abs/1304.8108}{arXiv:1304.8108}.}
\bibentry{SWZ}{S.~Sun, Y.~Wang and J.~Zeng, \emph{A proof of Tomescu's generalized coloring conjecture}, \href{https://arxiv.org/abs/2612.11866}{arXiv:2612.11866}, 2026.}
\bibentry{TZ}{Y.~Tang and Y.~Zhao, \href{https://doi.org/10.1017/fms.2026.10314}{\emph{Number of independent transversals in multipartite graphs}}, Forum Math.\ Sigma \textbf{14} (2026), e157; \href{https://arxiv.org/abs/2504.03950}{arXiv:2504.03950}.}
\bibentry{WW}{I.~M.~Wanless and D.~R.~Wood, \href{https://doi.org/10.1137/21M1421015}{\emph{A general framework for hypergraph coloring}}, SIAM J.\ Discrete Math. \textbf{36} (2022), 1663--1677; \href{https://arxiv.org/abs/2008.00775}{arXiv:2008.00775}.}
\bibentry{Zh}{Y.~Zhao, \emph{The number of independent sets in a regular graph}, \href{https://arxiv.org/abs/0909.3354}{arXiv:0909.3354}.}
\provenance{Sinity directed the project. The mathematics, the Lean proofs, the computations and this text were produced by AI systems (OpenAI GPT-6.3 Astra, Anthropic Claude Fable~5.2 and Claude Opus~5.6). Every written proof was read by an AI agent other than the one that found it. No human mathematical review has taken place. \textbf{Changes since version~1:} Theorem~A is new, and Theorems~3.1 and~3.2 are now deduced from it. Theorems~3.3, 4.3 and~4.4, Section~10 and the appendices are new, and the old Sections~10 and~11 are now 11 and~12. Theorems~3.1, 3.2, 4.1 and~9.1 are now in Lean, and in Theorem~9.1 the condition $n\ge3$ is gone. The numbers of the theorems of version~1 have not changed.}
\end{document}